\documentclass[a4paper, 10pt]{article}
\pdfoutput=1

\usepackage{amsfonts,amsmath,amssymb,mathtools,microtype} 
\usepackage{relsize}
\usepackage[dvipsnames]{xcolor} 
\usepackage[noBBpl]{mathpazo} 

\DeclareFontFamily{U}{cmr}{}

\DeclareFontShape{U}{cmr}{m}{n}{
<-6> cmr5
<6-7> cmr6
<7-8> cmr7
<8-9> cmr8
<9-10> cmr9
<10-12> cmr10
<12-> cmr12}{}

\DeclareSymbolFont{Xcmr} {U} {cmr}{m}{n}
\DeclareMathSymbol{\Delta}{\mathord}{Xcmr}{'001}
\DeclareMathSymbol{\Upsilon}{\mathord}{Xcmr}{'007}
\DeclareMathSymbol{\Omega}{\mathord}{Xcmr}{'012}

\usepackage[labelsep = period, labelfont = bf, justification = centering]{caption}
\usepackage{float,graphicx,subcaption}
\DeclareCaptionSubType*[roman]{figure}

\usepackage{booktabs,makecell}
\usepackage{enumitem}
\setlist[itemize]{topsep=0ex,itemsep=0ex,parsep=0.4ex}
\setlist[enumerate]{topsep=0ex,itemsep=0ex,parsep=0.4ex}

\usepackage[left = 2.5cm, right = 2.5cm, top = 2.5cm, bottom = 2.5cm, headsep = 12pt, headheight = 15pt]{geometry}
\usepackage{parskip}

\usepackage{amsthm,aliascnt}
\usepackage[T1]{fontenc}

\usepackage[utf8]{inputenc}
\usepackage[UKenglish]{babel}

\usepackage[hyphens]{url} 
\usepackage[linktoc = all, hidelinks, colorlinks, unicode=true, pagebackref=true]{hyperref} 
\usepackage[capitalise, compress, nameinlink, noabbrev]{cleveref} 

\hypersetup{linkcolor={blue!70!black}, citecolor={green!70!black}, urlcolor={blue!70!black}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{conjecture}{theorem}

\aliascntresetthe{conjecture}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\theoremstyle{definition}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{claim}{Claim}{Claims}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{fact}{Fact}{Facts}
\crefname{observation}{Observation}{Observations}
\crefname{proposition}{Proposition}{Propositions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{\S}{\S\S}
\Crefname{section}{Section}{Sections} 
\crefname{subsection}{\S}{\S\S}
\Crefname{subsection}{Subsection}{Subsections} 

\IfFileExists{matha10.tfm}{%
\DeclareFontFamily{U}{matha}{\hyphenchar\font45}
\DeclareFontShape{U}{matha}{m}{n}{
<5> <6> <7> <8> <9> <10> gen * matha
<10.95> matha10 <12> <14.4> <17.28> <20.74> <24.88> matha12
}{}
\DeclareSymbolFont{matha}{U}{matha}{m}{n}

\DeclareMathSymbol{\specialuparrow}{\mathrel}{matha}{"D2}
\DeclareMathSymbol{\specialrightarrow}{\mathrel}{matha}{"D1}
}{\newcommand{\specialuparrow}{\uparrow}}

\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{
\ifcase #1 Not cited.%
\or $\specialuparrow$#2%
\else $\specialuparrow$#2%
\fi%
}

\renewcommand{\epsilon}{\varepsilon}
\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}

\newcommand{\defn}[1]{\textcolor{Maroon}{\emph{#1}}}
\newcommand*{\eps}{\varepsilon}

\newcommand*{\cA}{\mathcal{A}}
\newcommand*{\cB}{\mathcal{B}}

\newcommand*{\cL}{\mathcal{L}}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\cC}{\mathcal C}

\newcommand{\stir}[2]{\left\{\begin{matrix}#1\\#2\end{matrix}\right\}}
\DeclareMathOperator{\tr}{tr}

\hypersetup{pdftitle={Uniform Turan densities of graph suspensions},
pdfsubject={Extremal hypergraph theory},pdfkeywords={uniform Turan density, suspension, palette, graph colouring}}
\title{Uniform Tur\'an densities of graph suspensions}
\author{Laihao Ding\footnotemark[1] \qquad Linghui Kong\footnotemark[2]}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a graph $F$, let $S_F^{(k)}$ be the $k$-graph obtained by adjoining
the same $k-2$ new vertices to every edge of $F$. We determine the
$(k-2)$-uniform Tur\'an density of $S_F^{(k)}$ for every fixed $k\ge4$
when $q=\chi(F)-1$ is sufficiently large. If $q$ is even, the answer
is a polynomial in $1/q$, given by a fixed-point-free involution.
For odd $q$, an extremal weighted construction has one cycle of length
three and $(q-3)/2$ transpositions. We determine its weights by a
polynomial equation of degree at most $k-1$. The first correction to the even
formula is $-3\binom{k}{4}q^{-4}$; the gain from optimising the
weights is of order $q^{-6}$. Our proof uses a comparison with
bipartite graphs in inclusion--exclusion and a stability argument for
probability distributions on $[q]^{k-1}$. We also determine the dual
DP colour function of each complete graph for all sufficiently large
list sizes.
\end{abstract}

\renewcommand{\thefootnote}{\fnsymbol{footnote}} 


\footnotetext[1]{School of Mathematics and Statistics, and Key Laboratory of Nonlinear Analysis \& Applications (Ministry of Education), Central China Normal University, Wuhan 430079, China. Email: \texttt{dinglaihao@ccnu.edu.cn}.}

\footnotetext[2]{School of Mathematics and Statistics, Central China Normal University, Wuhan 430079, China.}

\renewcommand{\thefootnote}{\arabic{footnote}} 

\section{Introduction}\label{sec:intro}

\subsection{Graph suspensions and uniform density}
Let $F$ be a finite simple graph with at least one edge and let $X$
be a set of $k-2$ vertices disjoint from $V(F)$. The \defn{$k$-uniform
suspension} of $F$ is the $k$-graph $S_F^{(k)}$ with vertex set
$V(F)\cup X$ and edge set
\[
  E(S_F^{(k)})=\{X\cup\{u,v\}:uv\in E(F)\}.
\]
We call $X$ the \defn{core}. A copy of $S_F^{(k)}$ in a $k$-graph is
precisely a copy of $F$ in the link of a set of $k-2$ vertices.
This observation makes suspensions a natural family on which to compare
different notions of hypergraph density. For the ordinary Tur\'an problem
see Cheng, Gerbner, Hama Karim and Zhou~\cite{CGKZ}; for the role of
suspensions in degree Tur\'an problems see Ai, Ding, Liu and Yang~\cite{ADLY}.

For a $(k-2)$-graph $J$ write $\mathcal K_k(J)$ for the family of
$k$-sets all of whose $(k-2)$-subsets are edges of $J$. A $k$-graph
$H$ on $n$ vertices is \defn{$(d,\eta,k-2)$-dense} if
\[
 |E(H)\cap\mathcal K_k(J)|\ge d|\mathcal K_k(J)|-\eta n^k
\]
for every $(k-2)$-graph $J$ on $V(H)$. For a $k$-graph $G$, its
\defn{$(k-2)$-uniform Tur\'an density} $\pi_{\mathrm u}^{(k-2)}(G)$
is the supremum of all $d\in[0,1]$ such that, for every $\eta>0$,
there are arbitrarily large $G$-free $(d,\eta,k-2)$-dense $k$-graphs.

When $k=3$, the test above concerns all subsets of the vertex set and
$S_{K_r}^{(3)}$ is the star with $r$ leaves. Reiher, R\"odl and
Schacht~\cite{RRS} gave a lower bound for stars and determined the
density for $r=3$. Lamaison and Wu~\cite{LW} proved that their lower
bound is sharp for $r\ge48$, giving the density
\[
 \frac{r^2-5r+7}{(r-1)^2}=1-\frac3{r-1}+\frac3{(r-1)^2}.
\]
Lin and Zhou~\cite{LZ} extended this to $r\ge9$.
The palette theorem of Lamaison~\cite{Lam} and its higher-uniformity
extension by Lin, Sun, Wang and Zhou~\cite{LSWZ} allow one to study these
questions by colouring the faces of a single edge.
It is natural to ask whether the formula for stars has an analogue for
suspensions in higher uniformity. We show that it does, but that for
every $k\ge4$ the answer depends on the parity of $\chi(F)$.

\subsection{Main results}
Put $q=\chi(F)-1$, $h=1/q$, $m=k-1$, $A=\binom{k}{2}$ and
$D=3\binom{k}{4}$. For an integer $j\ge0$ define
\begin{equation}\label{eq:polynomials}
 P_j(y)=\sum_{i=0}^j\stir{j}{i}\prod_{s=0}^{i-1}(y-2s),
 \qquad b_k(h)=h^kP_k(1/h),\qquad B_k(q)=b_k(1/q),
\end{equation}
where the braces denote Stirling numbers of the second kind and
$P_0=1$. In particular $b_k$ is a polynomial.
For odd $q>3$ let $\alpha_0=1$, $\alpha_j=3j$ for $j\ge1$, and set
\begin{equation}\label{eq:W}
 W(x)=\sum_{j=0}^k\binom{k}{j}\alpha_j x^jP_{k-j}(q-3),
 \qquad G(x)=\frac{W(x)}{(q-3+3x)^k}.
\end{equation}
We suppress the dependence of $G$ and $W$ on $k$ and $q$.

\begin{theorem}\label{thm:main}
For every integer $k\ge4$ there exists $q_0(k)$ such that, if
$q=\chi(F)-1\ge q_0(k)$, then
\begin{equation}\label{eq:answer}
 \pi_{\mathrm u}^{(k-2)}(S_F^{(k)})=
 \begin{cases}
  B_k(q) & \text{if $q$ is even},\\
  \displaystyle\max_{x\ge0}G(x)=G(x_*) & \text{if $q$ is odd}.
 \end{cases}
\end{equation}
In the odd case $x_*$ is the unique maximiser of $G$ and the unique
root in $[1/2,3/2]$ of
\begin{equation}\label{eq:stationary}
 (q-3+3x)W'(x)-3kW(x)=0.
\end{equation}
\end{theorem}

The formula is uniform over all graphs $F$ with the specified chromatic
number. The cancellation of the leading terms in \eqref{eq:stationary}
shows that the odd answer is algebraic of degree at most $k-1$.
We show in \cref{cor:degree} that this bound is attained for infinitely
many $q$ in each of uniformities four, five and six.
To describe the size of the two corrections to $B_k(q)$, put
$a_k=(k-2)(k-3)/6$.

\begin{corollary}\label{cor:loss}
For fixed $k\ge4$, as $q$ tends to infinity through odd integers,
\begin{align}
 G(1)&=B_k(q)-Dq^{-4}+O_k(q^{-5}),\label{eq:loss}\\
 x_*&=1-a_k q^{-2}+O_k(q^{-3}),\label{eq:xstar}\\
 G(x_*)&=G(1)+3A a_k^2 q^{-6}+O_k(q^{-7}).\label{eq:gain}
\end{align}
For both parities we have
\begin{equation}\label{eq:asymptotic}
 \pi_{\mathrm u}^{(k-2)}(S_F^{(k)})=
 1-Ah+\binom A2h^2-\left(\binom A3-\binom k3-3\binom k4\right)h^3+O_k(h^4).
\end{equation}
\end{corollary}

The upper bound common to the two cases admits an explicit threshold.
We give a general expression in \eqref{eq:general-threshold} and smaller
ones in the first three uniformities.

\begin{theorem}\label{thm:general}
If $k\ge4$ and $q\ge Q_k$, with $Q_k$ as in
\eqref{eq:general-threshold}, then
$\pi_{\mathrm u}^{(k-2)}(S_F^{(k)})\le B_k(q)$, with equality for even $q$.
For $k=4,5,6$ the same conclusion holds in the following ranges:
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$k$ & Range & $B_k(q)$, where $h=1/q$\\
\midrule
4 & $q\ge1300$   & $1-6h+15h^2-13h^3$\\
5 & $q\ge8400$   & $1-10h+45h^2-95h^3+75h^4$\\
6 & $q\ge150000$ & $1-15h+105h^2-390h^3+735h^4-541h^5$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
These bounds on $q$ are sufficient for the upper bound and the even case.
The proof of the odd case of \cref{thm:main} does not give a numerical
threshold. For example, in uniformity five the odd answer is
\[
 1-10h+45h^2-95h^3+60h^4+42h^5+30h^6+O(h^7).
\]
We give its exact defining equation in \cref{sec:weight}.

\subsection{A related counting problem}
Suppose that each vertex of $K_k$ is given a separate list of $q$
colours. Between the lists at the ends of each edge choose a perfect
matching. Such a system is called a \defn{full $q$-fold DP-cover}.
A DP-colouring chooses one colour from each list so that no chosen
pair is matched. The largest possible number of such colourings is
the \defn{dual DP colour function} $P^*_{\mathrm{DP}}(K_k,q)$.
Mudrock and Sharbel~\cite{MS} determined this function for $K_4$
and found the first four terms for arbitrary fixed $k$. The polynomial
$P_k$ in \eqref{eq:polynomials} counts the colourings of their all-negative
construction for even $q$.
The method used for suspensions also gives the following result.

\begin{theorem}\label{thm:DP}
For each fixed $k\ge4$ and all sufficiently large $q$,
\[
 P^*_{\mathrm{DP}}(K_k,q)=
 \begin{cases}
 P_k(q)&\text{if $q$ is even},\\
 W(1)&\text{if $q$ is odd}.
 \end{cases}
\]
The even formula holds for $q\ge8\cdot 2^{\binom{k}{2}}$, and for
$k=5$ it holds for every even $q\ge10$.
\end{theorem}

In particular, the two polynomials are distinct by \eqref{eq:loss}.
This answers the eventual polynomiality question in \cite[Question~5]{MS}
and gives the large-list case of \cite[Question~4]{MS}.
For suspensions the freedom to weight the lists changes the answer:
for large odd $q$ the density strictly exceeds $P^*_{\mathrm{DP}}(K_k,q)/q^k$.

\subsection{Overview of the proof}
We first explain why the parity of $q$ enters the problem.
A palette for a suspension may be specified by $\binom{k}{2}$ forbidden
pair relations. Suppose for the moment that each is a perfect matching.
On any forest of $r$ edges the probability that all prescribed matches
occur is $q^{-r}$. The first choices that affect inclusion--exclusion are
therefore on cycles. We want no consistent triangle, but we want every
path of length three to close. A single fixed-point-free involution
does both. For odd $q$, on any four positions there must be a loss of
at least three assignments if all triangles are avoided.

There are two difficulties in passing from this observation to the
density. The forbidden relations need not be matchings, and the same
colour can play different roles in the $k-1$ intervals around the core.
We deal with these difficulties in three steps.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item In \cref{sec:pal,sec:defect,sec:closure} we associate a layered
digraph with a palette. Its arc deficit controls the fluctuations of
all conditional degrees. Replacing bipartite intersections by averages
over their spanning forests gives an upper bound with three explicit
losses: excess missing mass, triangles and failures of paths to close.
This proves the even case.
\item In \cref{sec:partition,sec:cube,sec:windows} we show that a
near-optimal weighted system is $q$-partite and study the resulting
joint law of its $k-1$ labels. On three consecutive layers, a law
with uniform marginals need not be a mixture of permutations.
We isolate the possible nonintegral obstruction and rule it out
using the four-cycle loss.
\item In \cref{sec:local,sec:weight} we compare the joint law with
one supported on a single permutation pattern. The comparison keeps
track of the mass off this pattern separately from changes in the
marginals. It gives an exact inequality even when these changes are
arbitrarily small. We then optimise the remaining weight.
\end{enumerate}
We prove \cref{thm:DP} in \cref{sec:DP}. The smaller explicit
thresholds in \cref{thm:general} are proved in \cref{sec:appendix}.
\Cref{sec:counts} gives further counts for the constructions on four
positions.

\subsection{Notation}
All graphs are finite and simple. Digraphs may have opposite arcs.
We say that a digraph contains a \defn{transitive tournament} $T_r$
if it has a sequence of $r$ distinct vertices with every forward arc
present. The copy need not be induced.
We write $[q]=\{1,\ldots,q\}$, but index the positions of a word by
$0,\ldots,k-1$ and the layers by $0,\ldots,k-2$. We identify graphs
on the positions with subsets of the edge set of $K_k$, writing $ij$
for $\{i,j\}$ when $i<j$. For a permutation $p$ we write
$\mathrm{fix}(p)=|\{a:p(a)=a\}|$. Products of maps act from right
to left. Norms on vectors indexed by $[q]$ use counting measure;
norms of random variables use their probability law. Asymptotic
notation is for fixed $k$ and $q\to\infty$; the implied constants
are independent of $F$.

\section{Palettes and constructions}\label{sec:pal}
A \defn{$k$-palette} consists of a finite nonempty set $\cC$ of colours
and a set $\cA\subseteq\cC^k$ of allowed words. A $k$-graph $H$ is
\defn{colourable} by $(\cC,\cA)$ if there is an order on $V(H)$ and
a map $\varphi:\binom{V(H)}{k-1}\to\cC$ such that for every edge
$e=\{v_0<\cdots<v_{k-1}\}$ the word
$(\varphi(e\setminus\{v_i\}))_{i=0}^{k-1}$ lies in $\cA$.
We call a palette \defn{admissible} if it does not colour $S_F^{(k)}$.
We use the following form of the palette theorem.

\begin{theorem}[Lin, Sun, Wang and Zhou {\cite[Theorem~1.4]{LSWZ}}]\label{thm:palette}
For every $k$-graph $H$ with $k\ge3$,
\[
 \pi_{\mathrm u}^{(k-2)}(H)
  =\sup\left\{\frac{|\cA|}{|\cC|^k}:
       (\cC,\cA)\text{ does not colour }H\right\}.
\]
\end{theorem}
We can equivalently take the supremum of $\mu^{\otimes k}(\cA)$
over palettes with a probability distribution $\mu$ on $\cC$.
Indeed, for rational weights replace each colour by a set of clones
of the corresponding size. Any colouring by clones projects to an
original colouring. Approximation gives the assertion for real weights.

\subsection{Pair relations and the auxiliary digraph}
For $i<j$ let $R_{ij}$ be the projection of $\cA$ onto positions
$i,j$. The \defn{pair closure} of $\cA$ consists of all words
$(c_0,\ldots,c_{k-1})$ with $(c_i,c_j)\in R_{ij}$ for every $i<j$.
More generally we may prescribe any family of relations $R_{ij}$
and use the same rule, even if some pairs never extend to a word.

For a family of relations form a digraph $\mathcal D$ on $m$ copies of
$\cC$, writing $c^s$ for the copy of $c$ in layer $s$. For $s\le t$
put
\begin{equation}\label{eq:arcs}
 a^s\longrightarrow b^t\quad\Longleftrightarrow\quad
   (b,a)\in R_{s,t+1}.
\end{equation}
If $s<t$, include the reverse arc as well. Loops are initially permitted.

\begin{lemma}\label{lem:free}
Pair closure preserves admissibility and does not decrease the density.
For the projections of an admissible palette, $\mathcal D$ is loopless
and $T_{q+1}$-free.
\end{lemma}
\begin{proof}
Fix an order on $X\cup V(F)$. Let $s(v)$ be the number of core
vertices preceding $v$ and write $a_v=\varphi(X\cup\{v\})$.
For $uv\in E(F)$ with $u<v$, the positions of $u,v$ in the edge
$X\cup\{u,v\}$ are $s(u),s(v)+1$. The colours at these positions
are $a_v,a_u$, respectively. Every other face of the edge contains
both $u$ and $v$ and belongs to no other edge. Thus a choice of the
$a_v$ extends to a colouring exactly when each required pair lies in
its projection. Extensions on different edges can be chosen
independently. This proves the assertion about pair closure.

A loop allows all vertices of $F$ to use its state in the same
interval. If there is a $T_{q+1}$, sort its vertices by layer,
retaining the tournament order within each layer. Cross-layer arcs
are bidirectional, so every forward arc is still present. Take a
proper $(q+1)$-colouring of $F$ and assign its colour classes, in
order, to these states, using the indicated core intervals. The
extension criterion gives a colouring, a contradiction.
\end{proof}

In particular, for a loopless system of actual projections the existence
of a $T_r$ is equivalent to colourability of $S_{K_r}^{(k)}$:
a colouring of the latter gives $r$ distinct states in the base order.
We use only the necessary condition of \cref{lem:free} for general $F$.

\subsection{Label maps}
Given maps $\lambda_s:\cC\to[q]$ for $0\le s<m$, allow precisely
the words satisfying
\begin{equation}\label{eq:labels}
 \lambda_{j-1}(c_i)\ne\lambda_i(c_j)\qquad(0\le i<j<k).
\end{equation}
These relations give a complete bidirected $q$-partite digraph, the
part of $c^s$ being $\lambda_s(c)$. The palette is admissible:
the labels $\lambda_{s(v)}(a_v)$ would give a proper $q$-colouring
of $F$. This argument needs no extension assumption on the relations.

First suppose $q$ is even. Take the uniform law on $\cC=[q]$, let
$p$ be a fixed-point-free involution and set $\lambda_s=p^s$.
The substitution $c_i=p^iy_i$ transforms \eqref{eq:labels} into
\begin{equation}\label{eq:involution}
 y_j\ne p(y_i)\qquad(i<j).
\end{equation}
A word uses at most one label in each transposition pair. If exactly
$r$ labels occur, partition the positions into their $r$ nonempty
equality classes, then assign the classes successively to labels
from distinct pairs. This gives
$\stir{k}{r}\prod_{i=0}^{r-1}(q-2i)$ possibilities.
The resulting density is $B_k(q)$. Equivalently, counting the choices
in each pair by an exponential generating function gives
\begin{equation}\label{eq:P-egf}
 P_k(y)=k![z^k](2e^z-1)^{y/2}.
\end{equation}
The identity extends from even integers $y$ to all $y$, since both
sides are polynomials in $y$ of degree at most $k$.

For odd $q>3$, let $E$ be a set of three exceptional labels, and let $p$ be
a three-cycle on $E$ and a product of transpositions on its
complement $O$. Again take $\cC=[q]$ and $\lambda_s=p^s$. For $x\ge0$ give each label in $O$ weight
$a=1/(q-3+3x)$ and each in $E$ weight $b=xa$. If $C_i$ are
independent colours with this law, then $Y_i=p^{-i}C_i$ are
independent with the same law. In these variables
the exclusions become $Y_j\ne p^{-1}Y_i$ for $i<j$.
A word on the ordinary labels uses at most one member of each
pair; the number of such words of length $r$ is $P_r(q-3)$.
On the three-cycle, the first exceptional label excludes one of the
other two from every later position. Thus at most two exceptional
labels occur. For a pair of such labels, say $u,p(u)$, every $u$
must precede every $p(u)$. There are three constant words, and for each of the three
pairs there are $j-1$ choices of the change of label. This gives
$3+3(j-1)=3j$ words on $j\ge1$ positions. Choosing those positions
gives a density of $G(x)$ in \eqref{eq:W}. Equivalently,
\begin{equation}\label{eq:egf}
 G(x)=k![z^k](2e^{az}-1)^{(q-3)/2}(1+3bz e^{bz}).
\end{equation}

We shall also use templates in which the successive label maps are
$\lambda_{s+1}=p_s\lambda_s$, $\lambda_0=\mathrm{id}$,
and each $p_s$ agrees with $p$ on $O$ and is $p$ or $p^{-1}$ on $E$.
They have exactly the same density at these weights. Indeed the
permutations commute. Writing $P_s^\circ=\lambda_s$ and
$C_i=P_i^\circ Y_i$ (extend the maps by one arbitrary such step),
the forbidden equation for $i<j$ becomes $Y_j=p_{j-1}^{-1}Y_i$.
On $E$, as long as only one colour has appeared there are two choices
at each new exceptional position, and once two colours have appeared
there is exactly one choice, one of those two: the two distinct forbidden images include the third label.
Thus a word is
specified by its first colour and the position of its first change,
if any. This again gives $3j$. We call these the standard templates.

Comparing \eqref{eq:egf} at $x=1$ with \eqref{eq:P-egf}, we obtain
\[
 G(1)=k![z^k](2e^{hz}-1)^{q/2}\left(1-\frac{(hz)^4}{8}
                      +O((hz)^5)\right),
\]
since $(1+3te^t)(2e^t-1)^{-3/2}=1-t^4/8+O(t^5)$.
Here and below we may work with formal series truncated after degree
$k$. As $(2e^{hz}-1)^{q/2}=e^z+O_k(h)$ coefficientwise, the first
correction is $-k!h^4/(8(k-4)!)=-Dh^4$. This proves \eqref{eq:loss}.

\subsection{The bipartite polynomial}
For an edge set $H\subseteq E(K_k)$ define its \defn{rank} by
$r(H)=k-c(H)$, where $c(H)$ counts all components, including isolated
vertices. Let $\cB_k$ consist of the bipartite edge sets on these
positions. The following identity explains the choice of comparison
polynomial in the upper bound.

\begin{lemma}[Polynomial identity]\label{lem:polynomial}
As a polynomial in $h$,
\begin{equation}
 b_k(h)=\sum_{H\in\cB_k}(-1)^{|H|}h^{r(H)}.
 \label{eq:bip-polynomial}
\end{equation}
Its first coefficients are
\begin{equation}
 b_k(h)=1-Ah+\binom A2h^2
 -\left(\binom A3-\binom k3-3\binom k4\right)h^3+O_k(h^4).
 \label{eq:first-coefficients}
\end{equation}
\end{lemma}
\begin{proof}
In the involution construction, the bad equalities on $H$ can
be satisfied if and only if $H$ is bipartite. In that case
each component has exactly $q$ assignments, one for each choice
of its root colour, giving probability $q^{-r(H)}$. Inclusion--exclusion
proves \eqref{eq:bip-polynomial} at $h=1/q$ for every positive
even $q$, and hence proves the polynomial identity. Ranks one
and two give the one-edge and two-edge forests. At rank three
the bipartite graphs are the three-edge forests and the four-cycles.
There are $\binom A3-\binom k3$ of the former and $3\binom k4$
of the latter, proving the expansion.
\end{proof}

In particular,
\begin{align}
 b_4(h)&=1-6h+15h^2-13h^3,\label{eq:b4}\\
 b_5(h)&=1-10h+45h^2-95h^3+75h^4,\label{eq:b5}\\
 b_6(h)&=1-15h+105h^2-390h^3+735h^4-541h^5.\label{eq:b6}
\end{align}

\begin{remark}\label{rem:fourperm}
For $k=4$ the role of cycles can be seen directly. For a derangement
$p$ use $\lambda_0=\lambda_2=\mathrm{id}$ and $\lambda_1=p$ with
uniform weights. On a word $(a,b,c,d)$ the six excluded equalities are
\[
 b=a,\quad c=p(a),\quad d=a,\quad c=b,\quad
 d=p^{-1}(b),\quad d=c.
\]
No triangle can occur. Each spanning tree admits $q$ assignments
and the cycles $0123$, $0132$, $0213$ admit $q,\mathrm{fix}(p^2),q$
assignments, respectively. Inclusion--exclusion gives the density
\[
  B_4(q)-\frac{q-\mathrm{fix}(p^2)}{q^4}.
\]
In particular, for $q\ge3$ a cyclic shift loses $q^{-3}$, whereas
the odd construction loses only $3q^{-4}$ before reweighting.
The same cyclic-shift count holds for the maps
$(\mathrm{id},p,p^2)$: after the change $c_i=p^iy_i$ the three
cycle counts are $\mathrm{fix}(p^2),q,q$.
\end{remark}

\begin{remark}\label{rem:small}
For $q=1$ the answer is zero by \cref{lem:free}: a loopless
$T_2$-free digraph has no arcs, so an admissible palette has no words. For $k=3$ and either $q=2$ or $q\ge8$,
the star results of \cite{RRS,LZ} give $B_3(q)$ for all $F$:
every palette colouring the star with $q+1$ leaves colours $S_F^{(3)}$
by pulling the ordered states back along a proper colouring of $F$.
Conversely, taking $\lambda_0=\mathrm{id}$ and $\lambda_1$ any
derangement in \eqref{eq:labels} gives $1-3h+3h^2$, since the three
excluded equalities cannot all hold.
\end{remark}

\section{The excess in the pair relations}\label{sec:defect}
We now work with prescribed relations whose digraph is loopless
and $T_{q+1}$-free. By \cref{lem:free} this suffices for upper bounds.
Choose $C_0,\ldots,C_{k-1}$ independently with law $\mu$ on the
colour set. For each edge $e=ij$ put
\begin{equation}\label{eq:bad}
 B_{ij}=\{(C_i,C_j)\notin R_{ij}\},\qquad
 \delta_e=\Prb(B_e),\qquad f_e^v(a)=\Prb(B_e\mid C_v=a)\quad(v\in e).
\end{equation}
Write $S=\sum_e\delta_e$, $t=S-Ah$ and $d=\Prb(\bigcap_e B_e^c)$.
Let $M$ be any common upper bound for the conditional probabilities
$f_e^v$ on the positive support. We first explain how to obtain a small
$M$ without restricting the class of palettes.

\begin{lemma}\label{lem:weights}
One may maximise $d$ over the colour weights for the fixed relations
and discard colours of weight zero. At any such maximum, for each
remaining colour $a$,
\begin{equation}\label{eq:weight-id}
 \sum_{i=0}^{k-1}\Prb\left(\bigcup_e B_e\ \middle|\ C_i=a\right)
     =k(1-d).
\end{equation}
In particular $M=k(1-d)$ is a valid bound.
\end{lemma}
\begin{proof}
The objective is a homogeneous polynomial of degree $k$ on a compact
simplex. At a maximum its partial derivatives are equal on the positive
support, as is seen by transferring weight between two colours.
Their weighted average is $kd$ by homogeneity. The derivative at $a$
is the sum of the $k$ conditional success probabilities with $C_i=a$.
This proves \eqref{eq:weight-id}; every conditional bad degree is bounded
by one of the summands. Restricting the prescribed relations to the
support gives an induced subdigraph, so the forbidden-tournament
condition persists.
\end{proof}

\subsection{The weighted directed inequality}

Lamaison and Wu \cite[Lemma 6]{LW} prove that a loopless
$T_{q+1}$-free digraph on $n$ vertices satisfies
\[
 \sum_v\frac{1}{n-\max\{d^+(v),d^-(v)\}}\le q.
\]
The following weighted form is useful here. If $\nu$ is a
probability measure on the vertices and $d_\nu^\pm$ are weighted
degrees, then
\begin{equation}
 \E_\nu\frac{1}{1-\max\{d_\nu^+,d_\nu^-\}}\le q.
 \label{eq:CW}
\end{equation}
For rational weights, replace each vertex by an independent set
of clones of proportional size and apply the unweighted result.
A tournament cannot use two clones of the same original vertex,
so the blow-up stays $T_{q+1}$-free. General weights follow by
approximation on their positive support.

Put $g^\pm=1-d_\nu^\pm$ and $x=\min\{g^+,g^-\}$. Jensen's
inequality and \eqref{eq:CW} give $\E x\ge h$, and hence
\begin{equation}
 \E g^+=\E g^-\ge h.
 \label{eq:weighted-turan}
\end{equation}

\begin{lemma}[Variance from arc-defect excess]\label{lem:one-variance}
Suppose $g^\pm\le M$ everywhere and
$\E g^+=\E g^-=h+\eta$. Then $\eta\ge0$ and
\begin{equation}
 \E(g^+-h)^2+\E(g^--h)^2\le4M\eta.
 \label{eq:one-variance}
\end{equation}
\end{lemma}
\begin{proof}
Let $X_0=\E x-h$. Then $0\le X_0\le\eta$ and
\[
 \E\frac{(x-h)^2}{x}
 =\E x+h^2\E(1/x)-2h\le X_0.
\]
Since $x\le M$, this gives $\E(x-h)^2\le MX_0$.
For either $g=g^+$ or $g=g^-$,
\[
 (g-h)^2-(x-h)^2=(g-x)(g+x-2h)\le2M(g-x).
\]
Taking expectations gives
$\E(g-h)^2\le MX_0+2M(\eta-X_0)\le2M\eta$.
Add the two estimates.
\end{proof}

\subsection{Combining all layers and all pairs of layers}

Let
\[
 D_0=\sum_{s=0}^{m-1}\delta_{s,s+1},\qquad D_1=S-D_0.
\]
Apply \eqref{eq:weighted-turan} to each layer with the
colour measure $\mu$, and then to the equal mixture of all $m$ layers.
This gives
\begin{equation}
 D_0\ge mh,\qquad D_0+2D_1\ge m^2h.
 \label{eq:layer-turan}
\end{equation}
Consequently
\begin{equation}
 S\ge\frac{m(m+1)}2h=Ah,\qquad t:=S-Ah\ge0.
 \label{eq:slack}
\end{equation}

For $0\le s<m$ and $s<r<m$, define
\begin{align*}
 a_s&=\delta_{s,s+1}-h,& A_0&=\sum_sa_s,\\
 \eta_{sr}&=\frac{\delta_{s,s+1}+\delta_{r,r+1}
                       +2\delta_{s,r+1}}4-h.
\end{align*}
The individual $a_s$ and $\eta_{sr}$ are nonnegative, by the
one-layer and two-layer versions of \eqref{eq:weighted-turan}.
Direct summation and \eqref{eq:layer-turan} yield
\begin{equation}
 0\le A_0\le2t,\qquad
 \sum_{s<r}\eta_{sr}=\frac{(m-3)A_0+2t}{4}.
 \label{eq:mixture-slacks}
\end{equation}

Define the sum of squared conditional deviations by
\begin{equation}
 V=\sum_{e\in E(K_k)}\sum_{v\in e}\E(f_e^v-h)^2.
 \label{eq:variance}
\end{equation}

\begin{lemma}[Conditional deviations and total excess]\label{lem:variance}
If $f_e^v\le M$ for every edge, endpoint and colour, then
\begin{equation}
 V\le(24k-56)Mt=cMt,\qquad c=24k-56.
 \label{eq:variance-bound}
\end{equation}
\end{lemma}
\begin{proof}
Let $g_s^\pm$ be the directional defects in layer $s$, and set
$W_s=\E(g_s^+-h)^2+\E(g_s^--h)^2$. By
\cref{lem:one-variance}, $W_s\le4Ma_s$.

For the equal mixture of layers $s,r$, write $H^\pm$ for its
directional defects and set
\[
 Z_{sr}=\E_\nu(H^+-h)^2+\E_\nu(H^--h)^2\le4M\eta_{sr}.
\]
Put $F_{sr}^s=f_{s,r+1}^{r+1}$ and $F_{sr}^r=f_{s,r+1}^{s}$,
where the two subscripts denote the edge $\{s,r+1\}$. At a state
in layer $s$, its cross-layer conditional defect
$F_{sr}^{s}$ satisfies $H_s^\pm=(g_s^\pm+F_{sr}^{s})/2$;
there is an analogous identity in layer $r$. Use
$(2z-y)^2\le8z^2+2y^2$, average over the two signs, and add the
two layers. This gives
\[
 \|F_{sr}^{s}-h\|_2^2+\|F_{sr}^{r}-h\|_2^2
 \le8Z_{sr}+W_s+W_r.
\]
Each layer is in $m-1$ layer pairs. Therefore
\begin{align*}
 V&\le m\sum_sW_s+8\sum_{s<r}Z_{sr}\\
  &\le4mMA_0+32M\sum_{s<r}\eta_{sr}\\
  &=(12m-24)MA_0+16Mt\\
  &\le(24m-32)Mt=(24k-56)Mt.
\end{align*}
The last inequality uses $A_0\le2t$ and $12m-24\ge0$.
\end{proof}

In particular $M\ge h$. When $t=0$ the auxiliary digraph on the
positive support is a complete bidirected $q$-partite graph with
each part of mass $h$ in every layer. This follows from the partition
inequality \eqref{eq:furedi} below: the all-layer mixture has arc
mass $1-h$ by \eqref{eq:mixture-slacks}, so its internal arc mass
is zero, all crossing arcs are present and the parts are balanced.
Since $a_s=0$ for every $s$, the sum of the squared part masses in
each layer is also $h$, forcing balance in that layer.

\section{A comparison with bipartite intersections}\label{sec:closure}
The proof of the upper bound has two parts. We first replace
intersections of events on a bipartite graph by intersections on its
spanning forests. The error from this replacement and all non-bipartite
graphs can be charged to triangles and to three-edge paths that fail
to close. We then expand the forest probabilities about $h$.

We use the following constants throughout this section:
\begin{equation}\label{eq:constants}
 \begin{gathered}
 L=kA,\quad c=24k-56,\quad N_k=2^A,\quad
 C_*=\frac{3^{k-2}-1}{4},\quad E_k=\frac{N_k(k-1)}{A},\\
 U_k=(A-1)\left(1+\frac{cL}{2}\right),\qquad
 V_k^*=E_k(1+cC_*L^2).
 \end{gathered}
\end{equation}
Set
\begin{equation}\label{eq:general-threshold}
 Q_k=\left\lceil\max\{8N_kL,\,4U_k,\,2\sqrt{V_k^*}\}\right\rceil.
\end{equation}
The notation $V_k^*$ denotes a numerical constant and is distinct
from the squared deviations $V$ in \eqref{eq:variance}.

\subsection{Closing paths}
For $H\subseteq E(K_k)$ let
\[
 E_H=\bigcap_{e\in H}B_e,\qquad p(H)=\Prb(E_H),
 \qquad p(\varnothing)=1.
\]
The statements in this subsection need only independent coordinate
variables and the pointwise bound $f_e^v\le M$; they do not use
the auxiliary digraph. In particular they also apply to
matching relations in a DP-cover.

Let $\tau$ be the sum of $p(T)$ over all triangles $T$ in $K_k$.
For each four-cycle $C$, put
\begin{equation}
 \omega_C=\frac14\sum_{P\text{ spanning path of }C}p(P)-p(C),
 \qquad \omega=\sum_{C\cong C_4}\omega_C.
 \label{eq:omega}
\end{equation}
All these quantities are nonnegative. If $P$ is a path with
three edges, its endpoints have a unique closing edge $e(P)$.
Writing $C(P)=P\cup\{e(P)\}$ and
$\eta_P=p(P)-p(C(P))$, we have
\begin{equation}
 \eta_P=\Prb(E_P\cap B_{e(P)}^{\mathrm c}),\qquad
 \sum_{P\cong P_4}\eta_P=4\omega.
 \label{eq:eta}
\end{equation}
Every graph here is a labelled edge set in $K_k$, counted once.

\begin{lemma}[Extending a core event]\label{lem:core-extension}
Suppose $0\le f_e^v\le M$. Let a graph $G\subseteq K_k$ contain
a connected graph $J$ on a vertex set $U$ of size $u\ge1$.
If an event $\mathcal E$ depends only on the coordinate variables
indexed by $U$, then
\begin{equation}
 \Prb(E_G\cap\mathcal E)
 \le M^{r(G)-u+1}\Prb(E_J\cap\mathcal E).
 \label{eq:core-extension}
\end{equation}
\end{lemma}
\begin{proof}
Contract $U$ within its component of $G$ and choose a spanning
tree of the contracted component. In every other component
choose a spanning tree. In total this selects $r(G)-u+1$ edges
outside $J$, forming trees attached to $U$ and separate tree
components. Dropping all other constraints gives an upper bound.
Integrate leaves outside $U$ successively. Each selected edge
costs at most $M$, by its conditional bad-degree bound; the
remaining event depends only on $U$. Isolated components
contribute a factor one. This proves the estimate.
\end{proof}

For a graph $H$, a spanning forest means one spanning tree in
each nontrivial component, together with its isolated vertices.
Define
\begin{equation}
 \overline p(H)=\frac1{|\mathcal T(H)|}
                      \sum_{T\in\mathcal T(H)}p(T),
 \label{eq:tree-average}
\end{equation}
where $\mathcal T(H)$ is the nonempty finite family of its
spanning forests.

\begin{lemma}[Bipartite completion]\label{lem:bip-completion}
Suppose $0\le f_e^v\le M$. If $H$ is bipartite and contains
a cycle, then $r=r(H)\ge3$ and
\begin{equation}
 0\le\overline p(H)-p(H)\le4M^{r-3}\omega.
 \label{eq:bip-completion}
\end{equation}
For a forest the difference is zero. For a four-cycle the
difference is exactly $\omega_H$.
\end{lemma}
\begin{proof}
Fix a spanning forest $T$ of $H$. In every component use the
bipartition determined by $T$. Starting with $T$, repeatedly
add an absent edge joining the endpoints of a three-edge path.
This operation eventually completes each component to a complete
bipartite graph. Indeed, if an opposite-part pair is still
nonadjacent, a shortest path between it has odd length at least
three, and the first three edges of that path have a missing
closing edge. Each addition preserves the components and rank.
The resulting completed graph contains $H$.

Let $G_0=T,G_1,\ldots,G_s$ be this deterministic sequence, and
let $P_i$ be the path used to add $e_i$ at step $i$. An assignment
satisfying $T$ but not the completion has a first failed added
edge. At that step it satisfies $G_{i-1}$ and fails $B_{e_i}$.
By \cref{lem:core-extension}, with the four vertices of $P_i$
as the core, its probability is at most $M^{r-3}\eta_{P_i}$.
The paths $P_i$ are distinct: a path has a unique closing edge,
and every added edge is new. Therefore
\[
 0\le p(T)-p(H)
 \le\sum_i M^{r-3}\eta_{P_i}\le4M^{r-3}\omega.
\]
Average over $T$. For a four-cycle its spanning forests are
precisely its four spanning paths, giving the last assertion.
\end{proof}

\begin{lemma}[Odd-cycle reduction]\label{lem:odd-reduction}
Suppose $0\le f_e^v\le M$ and $H$ is non-bipartite of rank $r$.
If $H$ contains a triangle $T$, then
\begin{equation}
 p(H)\le M^{r-2}p(T)\le M^{r-2}\tau.
 \label{eq:triangle-extension}
\end{equation}
If $H$ is triangle-free, then $r\ge4$ and
\begin{equation}
 p(H)\le M^{r-2}\tau+4M^{r-3}\omega.
 \label{eq:odd-reduction}
\end{equation}
\end{lemma}
\begin{proof}
The first assertion is \cref{lem:core-extension} for a triangle
core. In the second case take a shortest odd cycle, of length
at least five. Its first three edges have a missing closing
edge; otherwise there would be a shorter odd cycle. Add that
edge. This produces a shorter odd cycle by replacing three
successive edges with the new edge. At each subsequent step,
choose a shortest odd cycle in the current graph, stopping once
a triangle is present. The added edges are all within an original
component, so the rank remains $r$.

As in the preceding proof, first failures are bounded in total
by $4M^{r-3}\omega$, because their three-edge paths are distinct.
If no addition fails, the assignment satisfies the final graph,
which contains a triangle. The first assertion bounds this
remaining probability by $M^{r-2}\tau$. An original odd cycle
of length at least five also shows that $r\ge4$.
\end{proof}

Define the signed spanning-forest functional
\begin{equation}
 \cL=\sum_{H\in\cB_k}(-1)^{|H|}\overline p(H).
 \label{eq:forest-functional}
\end{equation}

\begin{proposition}[Exact inclusion--exclusion with closure defects]
\label{prop:closure}
If every conditional bad degree is at most $M\le1$, then
\begin{equation}
 d\le\cL-(1-N_kM)\tau-(1-8N_kM)\omega.
 \label{eq:closure-master}
\end{equation}
In particular, if $8N_kM\le1$, then $d\le\cL$.
\end{proposition}
\begin{proof}
Use the full inclusion--exclusion identity
$d=\sum_{H\subseteq E(K_k)}(-1)^{|H|}p(H)$.
For forests the corresponding summand equals its summand in
$\cL$. Each four-cycle contributes the additional
negative term $-\omega_C$. Every other bipartite cyclic graph
has rank at least four. A positive summand has
$p(H)\le\overline p(H)$, so its difference can be discarded.
For a negative summand, \cref{lem:bip-completion} bounds the
difference by $4M\omega$. There are at most $N_k=2^A$ such graphs.

The triangle summands contribute exactly $-\tau$. Other
negative non-bipartite summands can be discarded for an upper
bound. Every positive non-bipartite summand has rank at least
three and contains a triangle, or is triangle-free of rank
at least four. By \cref{lem:odd-reduction} its probability
is at most $M\tau+4M\omega$, since $M\le1$. There are at
most $N_k$ of these summands. Combining all contributions gives
\eqref{eq:closure-master}.
\end{proof}

\subsection{Expansion over forests}
Set
\begin{equation}
 \varepsilon_e^v=f_e^v-h,\qquad\Delta_e=\delta_e-h,
 \qquad V_e=\sum_{v\in e}\E(\varepsilon_e^v)^2.
 \label{eq:residuals}
\end{equation}
Thus $\sum_e\Delta_e=t$, $\sum_eV_e=V$, and
$\Delta_e^2\le V_e/2$. For $r\ge2$ put
\[
 c_r=\frac{3^{r-1}-1}{4}.
\]

\begin{lemma}[Forest Taylor estimate]\label{lem:all-forests}
Suppose $h\le M$ and $0\le f_e^v\le M$. If $T$ is a forest
with $r\ge2$ edges, then
\begin{equation}
 \left|p(T)-h^r-h^{r-1}\sum_{e\in T}\Delta_e\right|
 \le c_rM^{r-2}\sum_{e\in T}V_e.
 \label{eq:forest-taylor}
\end{equation}
The constant and linear expressions are exact for $r=0,1$.
\end{lemma}
\begin{proof}
Write $Z_e=\1_{B_e}-h$. The integral of $|Z_e|$ in either
coordinate, conditional on the other, is at most $f_e^v+h\le2M$.
Consequently its integral operator has $L^2$ norm at most $2M$:
for any functions $a,b$, Cauchy--Schwarz with the measure having
density $|Z_e|$ gives
\[
 |\E[Z_ea(C_i)b(C_j)]|
 \le2M\|a\|_2\|b\|_2.
\]

We first show that for every forest $J$ with $s\ge2$ edges,
\begin{equation}
 \left|\E\prod_{e\in J}Z_e\right|
 \le\tfrac12(2M)^{s-2}\sum_{e\in J}V_e.
 \label{eq:centered-forest}
\end{equation}
Suppose some component has at least two edges, and choose two
leaves in that component. Integrating their coordinates turns
their two incident kernels into the conditional residuals
$\varepsilon_e^v$ at their neighbours. Integrate all branches
off the path between these leaves using the absolute row-integral
bound $2M$ for each edge. Along the remaining path apply the
$L^2$ operator bound. Branch factors act by multiplication
and have supremum norm at most the corresponding power of $2M$.
The result is at most
\[
 (2M)^{s-2}\|\varepsilon_{e_1}^{v_1}\|_2
                  \|\varepsilon_{e_2}^{v_2}\|_2.
\]
Here the other components are integrated by the same leaf bound.
If the two remaining endpoints coincide, the same estimate is
ordinary Cauchy--Schwarz with no intervening operator. The
inequality $2ab\le a^2+b^2$ proves \eqref{eq:centered-forest}.

If every component of $J$ is an edge, independence gives
$\E\prod Z_e=\prod\Delta_e$. Bound all but two factors by
$M$, and use $2|\Delta_e\Delta_f|\le\Delta_e^2+\Delta_f^2$
and $\Delta_e^2\le V_e/2$. This gives an even stronger bound
than \eqref{eq:centered-forest}.

Expand $\prod_{e\in T}(h+Z_e)$. The empty and singleton
subsets give the constant and linear terms. For $s\ge2$, an
edge of $T$ belongs to $\binom{r-1}{s-1}$ subsets of size $s$.
Since $h\le M$, \eqref{eq:centered-forest} bounds the remainder by
\[
 \frac12 M^{r-2}
 \sum_{s=2}^r2^{s-2}\binom{r-1}{s-1}\sum_{e\in T}V_e
 =c_rM^{r-2}\sum_{e\in T}V_e.
\]
\end{proof}

Let $n_{k,r}$ be the number of bipartite edge sets in $K_k$
of rank $r$. Define
\begin{equation}
 J_k(M)=\frac1A\sum_{r=2}^{k-1}n_{k,r}\,r c_r M^{r-2}.
 \label{eq:Jk}
\end{equation}

\begin{lemma}[Expansion of the signed forest functional]
\label{lem:functional-expansion}
If $h\le M$ and $0\le f_e^v\le M$ on the positive support for every incidence $v\in e$, then
\begin{equation}
 \left|\cL-b_k(h)-\frac{b_k'(h)}A t\right|
 \le J_k(M)V.
 \label{eq:functional-expansion}
\end{equation}
If also $h\le1$ and $M\le1$, then
\begin{align}
 \frac{b_k'(h)}A&\le-1+(A-1)h+E_kh^2,\label{eq:derivative-bound}\\
 J_k(M)&\le\frac{A-1}{2}+E_kC_*M.\label{eq:J-bound}
\end{align}
\end{lemma}
\begin{proof}
For a fixed graph $H$ average \eqref{eq:forest-taylor} over
its spanning forests. In the sum defining $\cL$, the
constant terms give $b_k(h)$ by \cref{lem:polynomial}.
All coordinate-index permutations preserve the family of
graphs and the uniform spanning-forest averages. Each edge
therefore has the same coefficient in the linear term. Its
value is $A^{-1}\sum_{H\in\cB_k}(-1)^{|H|}r(H)h^{r(H)-1}
=b_k'(h)/A$. This gives the linear term in
\eqref{eq:functional-expansion}.

For the absolute errors, the same symmetry without signs
shows that the total incidence weight of any edge among the
rank-$r$ spanning forests is $n_{k,r}r/A$. Summing the error
bounds gives $J_k(M)V$.

At ranks zero, one and two, there are $1,A,\binom A2$ bipartite
graphs, with the indicated signs. The rank-two contribution
to $J_k(M)$ is $(A-1)/2$, since $c_2=1/2$. For every higher
rank use $r\le k-1$, $c_r\le C_*$, and
$\sum_r n_{k,r}\le N_k$. Since $h^{r-1}\le h^2$ and
$M^{r-2}\le M$ for $r\ge3$, these estimates give
\eqref{eq:derivative-bound} and \eqref{eq:J-bound}.
\end{proof}

\subsection{Proof of the general upper bound}
\begin{proposition}\label{prop:general-penalty}
Suppose the auxiliary digraph is loopless and $T_{q+1}$-free,
all conditional bad degrees are at most $M$, where $h\le M\le Lh$,
and $q\ge Q_k$. Then
\begin{equation}
 d\le B_k(q)-\left(1-\frac{U_k}{q}-\frac{V_k^*}{q^2}\right)t
 \le B_k(q)-\frac12t.
 \label{eq:general-penalty}
\end{equation}
\end{proposition}
\begin{proof}
The condition $q\ge8N_kL$ gives $8N_kM\le1$. Thus
\Cref{prop:closure,lem:functional-expansion,lem:variance} imply
\[
 d\le b_k(h)+\frac{b_k'(h)}A t+J_k(M)V
 \le b_k(h)+\left(\frac{b_k'(h)}A+cMJ_k(M)\right)t.
\]
Using \eqref{eq:derivative-bound}, \eqref{eq:J-bound},
$M\le Lh$, and $t\ge0$, the coefficient of $t$ is at most
\[
 -1+(A-1)h+E_kh^2+cLh\left(\frac{A-1}{2}+E_kC_*Lh\right)
 =-1+U_kh+V_k^*h^2.
\]
Both positive terms are at most $1/4$ by the definition of $Q_k$.
\end{proof}

\begin{proof}[Proof of \cref{thm:general} for $q\ge Q_k$]
By \cref{lem:polynomial}, the absolute contribution of ranks at least
three to $B_k(q)$ is at most $N_kh^3$. Since $q\ge N_k$, we have
$B_k(q)\ge1-Ah>0$. Suppose there is an admissible palette of density
greater than $B_k(q)$. Take its pair closure and maximise the weights
as in \cref{lem:weights}. The resulting density $d$ still exceeds
$B_k(q)$, and $h\le M=k(1-d)<kAh=Lh$. Now \cref{prop:general-penalty}
gives $d\le B_k(q)$, a contradiction. Apply \cref{thm:palette} and,
for even $q$, the construction in \eqref{eq:involution}.
\end{proof}

For the odd case we must retain all three terms in the comparison.

\begin{lemma}\label{lem:penalty}
For a loopless $T_{q+1}$-free system with $M=O_k(h)$,
\begin{equation}\label{eq:penalty}
 d\le B_k(q)-(1-O_k(h))(t+\tau+\omega).
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:closure-master} without dropping the last two terms.
By \cref{lem:functional-expansion,lem:variance},
$\cL\le b_k(h)+(b_k'(h)/A)t+J_k(M)cMt$.
Here $b_k'(h)/A=-1+O_k(h)$ and $J_k(M)=O_k(1)$, as required.
\end{proof}

\section{A partition of the auxiliary digraph}\label{sec:partition}
In this section suppose that the weights maximise the density for the
prescribed relations on their support, that the auxiliary digraph is
loopless and $T_{q+1}$-free, and that $d\ge B_k(q)-C h^4$ for a fixed
constant $C>0$. By \cref{lem:weights}, $M=O_k(h)$, with constants here
also allowed to depend on $C$. Then \cref{lem:penalty} gives
$t+\tau+\omega=O_k(h^4)$. More precisely, for odd $q$ and
$d\ge G(1)$, \eqref{eq:loss} gives
\begin{equation}\label{eq:budget}
 t+\tau+\omega\le (D+O_k(h))h^4.
\end{equation}
The next lemma applies to either parity.

\begin{lemma}\label{lem:partition}
Fix $k\ge4$ and $C>0$. For all sufficiently large $q$, let a system
of pair relations have a loopless $T_{q+1}$-free auxiliary digraph.
If its weights maximise the density on their support and
$d\ge B_k(q)-Cq^{-4}$, then the auxiliary digraph on the positive
support has a partition into $q$ arc-free sets.
\end{lemma}
\begin{proof}
We give the quantitative argument, since a stability statement
for fixed $q$ with unspecified constants would not suffice.
For a loopless vertex-weighted $T_{r+1}$-free digraph of total weight $w$
and arc mass $e$ (sum of products of endpoint weights), there is
an $r$-partition with internal arc mass $I$ satisfying
\begin{equation}\label{eq:furedi}
 e+I\le (1-1/r)w^2.
\end{equation}
This follows by a maximum-semidegree induction, related to the
partition arguments in \cite{Furedi,KOTZ}. Choose an in- or
outneighbourhood $U$ of largest weight $u$ and put $Z=V\setminus U$.
Both directional degrees of every vertex are at most $u$.
The sum of both degrees over $Z$, weighted by vertex mass, is
therefore at most $2u(w-u)$; it counts arcs internal to $Z$ twice
and each crossing arc once.
The digraph on $U$ is $T_r$-free. Induction, using $Z$ as the
last part, gives
\[
 e+I\le \left(1-\frac{1}{r-1}\right)u^2+2u(w-u)
 =\left(1-\frac1r\right)w^2-
    \frac{r}{r-1}\left(u-\frac{r-1}{r}w\right)^2 .
\]
The case $r=1$ is immediate; empty parts are permitted.

Give each layer mass $1/m$ and its colours law $\mu$. The arc
deficit below $1-h$ is $(2t-A_0)/m^2=O(h^4)$.
By \eqref{eq:furedi}, internal arcs and missing crossing arcs both
have mass $O(h^4)$. Indeed, the internal mass is bounded by the deficit
by \eqref{eq:furedi}, and the missing crossing mass is at most
the deficit plus the internal mass since the complete crossing mass
is at most $1-h$. If $w_{sa}$ denotes the mass of part $a$ under the
conditional law of layer $s$, then
\[
 \sum_a w_{sa}^2\le\delta_{s,s+1}+O(h^4)=h+O(h^4),
 \qquad w_{sa}=h+O(h^2).
\]
Here the internal arc mass restricted to a layer and rescaled is
at most $m^2$ times the original internal mass. We also used
$0\le a_s\le2t$ and
$\sum_a(w_{sa}-h)^2=\sum_a w_{sa}^2-h$.
In particular the unconditional part weights are $h+O(h^2)$.

We use the following selection argument several times. For a state
$v$, let $b_a$ be the mass of its bidirectional neighbours in part $a$.
We claim $\min_a b_a=o(h)$ uniformly. Otherwise for
some fixed $\eps>0$ all $b_a\ge\eps h$ along a subsequence.
Choose one such neighbour independently from each part, proportionally
to its weight. The probability of any missing crossing arc among
the choices is at most $O(h^4)/(\eps h)^2=o(1)$: each missing
ordered pair of weights $w_x,w_y$ contributes at most
$w_xw_y/(\eps h)^2$ to the union bound, and their total product
weight is $O(h^4)$. A successful choice
and $v$ give a forbidden tournament. This proves the claim.
We need a single part to which almost all arcs in both
directions are missing. To obtain it, apply the
same selection to its outneighbours, and also to its inneighbours:
each direction has a part receiving only $o(h)$ neighbours.
These parts may at first be different.

In particular, each of the two total directional defects at a
state, under the layer mixture, is at least $h-o(h)$.
For a state $c^s$, denote its two within-layer defects by
$g_s^\pm(c)$ and its cross-layer defects by $f_{sr}(c)$,
$r\ne s$. Applying the same out- and inneighbour selection
with candidates entirely in layer $s$ gives
$g_s^\pm(c)\ge h-o(h)$, since that layer has all part weights
$h+O(h^2)$ and crossing error $O(h^4)$. Hence
\[
 g_s^+(c)+g_s^-(c)+\sum_{r\ne s} f_{sr}(c)
 \ge (m+1)h-o(h).
\]
Indeed, one within-layer defect plus the cross sum is $m$ times
the corresponding mixture defect. On the other hand, conditional
on $C_i=c$ the probability of the union of the bad events is
the sum of their conditional probabilities up to $O_k(h^2)$:
any two distinct edges cost at most $M^2$ by leaf integration
with the fixed vertex rooted. The same estimate holds unconditionally.
The weight optimality identity \eqref{eq:weight-id}
therefore yields
\[
 \sum_s\left(g_s^+(c)+g_s^-(c)+\sum_{r\ne s}f_{sr}(c)\right)
 =2S+O_k(h^2)=m(m+1)h+O_k(h^2).
\]
Indeed, after summing over the $k$ positions, the nonincident
events contribute $(k-2)S$ and the incident ones contribute the
displayed sum; unconditionally $1-d=S+O_k(h^2)$.
Thus every bracket is $(m+1)h+o(h)$, both within-layer defects
are $h+o(h)$, and both mixture defects are $h+o(h)$. For the last
two conclusions, write each bracket in either of the forms
$g_s^\mp(c)+m\,g_{\rm mix}^\pm(c^s)$, where $g_{\rm mix}^\pm$ are
the directional defects in the mixture. Both terms are already
bounded below by their respective leading terms up to $o(h)$.

The parts exceptional for the two directions must now coincide.
Indeed the outneighbour argument places all but $o(h)$ of the
outgoing defect in a single part; likewise for incoming defect.
If those parts differ, choose for each of the two parts a neighbour
in the abundant direction and for all remaining parts a bidirectional
neighbour. Each candidate set has mass $h-o(h)$, so the crossing
selection succeeds. Order the incoming neighbour first, then $v$,
then the outgoing neighbour, placing the other choices anywhere.
This gives a forbidden transitive tournament.

Assign each state to its common exceptional part. Two states
assigned to the same part cannot have even a single arc between
them: choose a common bidirectional neighbour in each of the other
$q-1$ original parts, again with candidate masses $h-o(h)$.
A successful crossing selection extends that arc to $T_{q+1}$.
This proves the desired partition.
\end{proof}

Complete all crossing arcs of this new partition. The resulting
relation system is exactly \eqref{eq:labels}, hence still admissible
and of no smaller density. For all sufficiently large odd $q$ we may therefore take the
maximum over all probability measures on the finite set $[q]^m$,
with the prescribed label exclusions. This maximum exists by compactness. It is at least $G(1)$ by the
construction, and hence equals the required density: every admissible
palette of density at least $G(1)$ is dominated by such a law, and every
such law defines an admissible weighted palette. The
associated auxiliary digraph is contained in the complete
$q$-partite digraph, so the preceding estimates apply to a maximising
measure as well. If $w_s$ is its layer-$s$ marginal and $u$ is
uniform on $[q]$, then
\begin{equation}\label{eq:marginal}
 t=\frac12\sum_s\|w_s-u\|_2^2+
   \frac12\left\|\sum_s(w_s-u)\right\|_2^2.
\end{equation}
Here $\|\cdot\|_2$ is the Euclidean norm. Indeed the defects are the scalar products $\langle w_s,w_r\rangle$
for $s\le r$. In particular each marginal differs from $u$ by
$O(h^2)$ in Euclidean norm and $O(h^{3/2})$ in $\ell^1$.

\begin{remark}
Both directions of a cloning operation may strictly decrease the density. For example,
take $k=4$, $\cC=\{0,1,2\}$ and the single allowed word $(1,0,2,0)$.
Its pair closure is unchanged. The underlying graph of
\eqref{eq:arcs} is a forest, yet the nonadjacent states $0^1,1^1$
cannot be symmetrised in either direction without losing the word.
Replacing the in- and outneighbourhoods of $0^1$ by those of $1^1$
empties $R_{12}$, and the opposite operation empties $R_{02}$.
This is why the partition argument uses both the near-extremal
density and optimality of the weights.
\end{remark}

\section{An obstruction for three labels}\label{sec:cube}
From now until the end of \cref{sec:weight} we take $q$ odd and
sufficiently large, except in lemmas with explicit hypotheses on $q$.
The partition lemma reduces the problem to a probability measure on $[q]^m$. A cycle uses only two entries of the
label vector at each vertex. The three cycles on four positions use
all three pairs of the incident entries. This leads to the following
question: how closely can the three pair marginals of a random triple
follow three given permutations?

We use counting normalisation on labels in this section. A
\emph{coupling} is a nonnegative array $L(x,y,z)$ on $[q]^3$ with
each one-dimensional marginal identically one. Its mass is $q$,
and its two-dimensional marginals are doubly stochastic.
A matching is a set of $q$ triples using every label once in
each coordinate. A matching array assigns mass one to each of its
triples. Call $L$ irreducible here if its support contains no matching.
This terminology refers only to this support property.

For three prescribed bijections on the three pairs of coordinates,
charge a triple one unit for each violated bijection. Independent
renaming of the coordinates puts the three target equations in the
form
\begin{equation}\label{eq:targets}
 x=y,\qquad y=z,\qquad z=\sigma(x).
\end{equation}
Let $C(L)$ denote the total charge, with multiplicities $L$.
Write $\|M\|_F$ for the Frobenius norm, and use $\ell^1$ for
entrywise sums of absolute values, without normalisation.

\begin{lemma}\label{lem:irreducible}
For every irreducible coupling $L$ and every set of targets, $C(L)\ge3$.
Moreover, along any sequence of irreducible couplings with $C(L)=3+o(1)$, after passing to a subsequence and independently renaming the labels
in each coordinate, $L$ is within $o(1)$ in $\ell^1$ of a mixture
of the following form:
\begin{itemize}
\item One label is named $0$. For each $i\ne0$ the mixture assigns
weight $\lambda_i\ge0$ to an array $L_i$, with $\sum_i\lambda_i=1$.
\item The array $L_i$ has mass $1/2$ at $(i,i,i),(i,0,0),(0,i,0),(0,0,i)$
and mass one on each remaining diagonal triple $(j,j,j)$,
$j\notin\{0,i\}$.
\end{itemize}
In particular each two-dimensional marginal $U$ satisfies
$q-\|U\|_F^2\ge1-o(1)$. If $q-\|U\|_F^2=1+o(1)$ for any one marginal, one weight is
$1-o(1)$, and the two-dimensional marginals are within $o(1)$
in $\ell^1$ of permutations with a single $2\times2$ block
of entries $1/2$.
\end{lemma}
\begin{proof}
It suffices to analyse $C(L)\le3+o(1)$, allowing constant sequences:
a counterexample to the lower bound could be repeated indefinitely. Use
\eqref{eq:targets}. Every moved first label costs at least one
per unit of mass, so there are at most three moved labels.

If $\sigma$ is the identity, some diagonal triple, say $(0,0,0)$,
is absent. The charge of every supported triple is at least its
number of zero coordinates, with equality only on constant triples
and triples with two zeros. Their summed lower bound is three.
All other supported triples have an integer slack of at least one,
so their total mass is $o(1)$. For $i\ne0$
the masses at $(i,0,0),(0,i,0),(0,0,i)$ each differ from
$1-L(i,i,i)$ by errors whose absolute sums over $i$ are $o(1)$.
If $b,c,d$ are the total masses of these three families,
the zero marginals give $b+c=1+o(1)$, $b+d=1+o(1)$ and $c+d=1+o(1)$.
Hence each family has total $1/2+o(1)$. Put $b_i=1-L(i,i,i)$ and $\lambda_i=b_i/\sum_{j\ne0}b_j$.
Then $\sum_{i\ne0}b_i=1/2+o(1)$, and the sum of all entrywise
errors in the claimed mixture is $o(1)$.

If $\sigma$ moves three labels, the lower bound is already three.
Near equality forces mass $o(1)$ outside the fixed diagonal and
the three patterns
\[
 (x,x,x),\quad(x,x,\sigma x),\quad(x,\sigma x,\sigma x)
\]
on the moved labels. All fixed diagonal entries are then positive.
On the three-cycle the marginal equations force the masses in each
of the three patterns to be constant up to $o(1)$ around the cycle:
compare the first and second marginals for the last pattern,
then the second and third for the middle one. Some pattern is
therefore positive throughout, giving a matching, a contradiction.

It remains to treat $\sigma=(0\ 1)$. Call $\{0,1\}^3$ the cube.
Let $K$ be the mass in it, $s$ the mass on mixed triples with
one or two cube coordinates, and $s'$ the mass on nonconstant
triples entirely outside. If $u$ counts cube coordinates with
multiplicity on mixed triples, then
\[
 K=2-u/3,\qquad u\le2s,\qquad
 C(L)\ge K+2s+2s'\ge2+4s/3+2s'.
\]
Thus $s+s'\le3/4+o(1)$, so every fixed diagonal is present.
The supported cube vertices contain no antipodal pair, as such a
pair completes a matching. Enlarge them, if necessary, by taking one
vertex of each antipodal pair. The resulting four vertices form
a face, a vertex and its three neighbours (a star), or a parity
class. For example, by cube symmetry include $000$ and choose one
of each of the three remaining complementary pairs. According as
zero, one, two or three vertices of Hamming weight one are selected one obtains
a parity class, a star, a face or a star. A face is impossible since
the omitted coordinate value would require $s\ge1$.

In the cube the charge is one except at the antipodal pair
$010,101$, where it is three. If the support lies in a star
centred at a charge-one vertex, count the three coordinate values
opposite to the centre. Their total mass is three, each cube row
contributes at most one, and mixed rows contribute at most $u$.
Thus $3\le K+u=2+2u/3$. This forces $s=3/4+o(1)$,
$u=3/2+o(1)$, and the mass at charge-three cube vertices is $o(1)$.
But one neighbour of the centre has charge three, and its opposite
coordinate value forces mass at least $1-s$ there, a contradiction.

For a star centred at a charge-three vertex, or for a parity class,
choose a charge-three vertex $v$ so the support is contained in
its three neighbours together with either $v$ or its antipode.
For a parity class, take the antipode of its unique charge-three
vertex. Count coordinate values opposite to $v$. Every cube row
in the support has charge at least its number of such values.
A mixed row has charge at least this number plus one: if it has
two such values, their pair violates its target since all three
targets fail at the antipode of $v$. Therefore
$C(L)\ge3+s+2s'$. Near equality gives $s+s'=o(1)$, ruling out
a star by $3\le K+u$. On a parity class the four masses are all
$1/2+o(1)$ by the marginal equations. Renaming the two labels in
a coordinate if necessary gives one of the displayed arrays.

Finally, for the mixture each two-dimensional marginal has
$U_{00}=1/2$, $U_{0i}=U_{i0}=\lambda_i/2$,
$U_{ii}=1-\lambda_i/2$, and other entries zero. Hence
\[
 q-\|U\|_F^2=\frac74-\frac34\sum_i\lambda_i^2.
\]
The error from an $o(1)$ perturbation in $\ell^1$ is $o(1)$.
This proves both the bound and its near-equality assertion.
\end{proof}

\section{The loss on four positions}\label{sec:windows}
\subsection{Uniform marginals and cycle traces}
Consider a sequence of laws on $[q]^m$ maximising the density
under \eqref{eq:labels}, with $q\to\infty$ through odd integers.
We proved \eqref{eq:budget} and \eqref{eq:marginal} for these laws.
First make all the one-dimensional marginals exactly uniform.
For each layer use a maximal coupling between $w_s$ and $u$ to
relabel that entry of a random vector, conditionally on its old
value. By \eqref{eq:marginal}, the probability of any change is
$O(h^{3/2})$. Write $\widehat\mu$ for the corrected law.
For a connected graph on $v$ vertices, its intersection probability
changes by $O_k(h^{v-1}h^{3/2})$: telescope one vertex at a time,
root a spanning tree at that vertex and integrate the other vertices.
This applies also to paths, and the conditional degrees of all
intermediate laws are $O(h)$. Indeed, in a single replacement the laws differ by $O(h^{3/2})$
in $\ell^1$ and the conditional spanning-tree probability is at most
$O_k(h^{v-1})$. Thus the errors in $\tau$ and $\omega$ are
$O_k(h^{7/2})$ and $O_k(h^{9/2})$, respectively. With
\eqref{eq:budget} this gives, for the corrected law,
\begin{equation}\label{eq:corrected}
 q^3\widehat\tau=o(1),\qquad q^4\widehat\omega\le D+o(1).
\end{equation}

Fix four coordinate positions $I$. At each position the three
incident edges select three distinct layers of its label vector.
In fact, the layer used at $i$ on the edge to $j$ is
$\ell(i,j)=j-\1_{\{j>i\}}$. The resulting triple has a coupling in counting normalisation
(multiply its law by $q$). The four triples are independent;
their laws need not agree unless the four positions are consecutive.
For a cycle, direct its traversal and take at each vertex the
two-dimensional marginal matrix, with the incoming label first
and outgoing label second. Summing the equalities around the
cycle gives $q^{-|C|}$ times the trace of the product of these
matrices. Write
\begin{equation}\label{eq:local}
 T_I=\sum_{C\cong K_3\text{ in }I}\tr\prod_{v\in C}U_{C,v},
 \qquad
 L_I=\sum_{C\cong C_4\text{ in }I}
       \left(q-\tr\prod_{v\in C}U_{C,v}\right).
\end{equation}
Here $U_{C,v}$ is the indicated marginal at $v$ and the product follows
the oriented cycle. In detail, assigning a common label $a_e$ to the
two ends of every edge $e$ of $C$ gives
\[
 \Prb(E_C)=q^{-|C|}\sum_{(a_e)_{e\in C}}\prod_{v\in C}
 U_{C,v}(a_{e^-(v)},a_{e^+(v)})
 =q^{-|C|}\tr\prod_{v\in C}U_{C,v},
\]
where $e^-(v),e^+(v)$ are the incoming and outgoing edges.
Every term in \eqref{eq:local} is nonnegative; since a three-edge path has probability
$h^3$, $\sum_I L_I=q^4\widehat\omega$ and
$\sum_I T_I=(k-3)q^3\widehat\tau$.

\begin{lemma}\label{lem:universal}
For odd $q\ge5$, any four independent couplings as in \eqref{eq:local} satisfy
$L_I+3T_I\ge3$.
\end{lemma}
\begin{proof}
Every coupling is a mixture of matching arrays and at most one
irreducible coupling: subtract the smallest entry of a supported
matching along that matching, and repeat while possible. Each subtraction removes a positive entry from the support, so the
process stops. The remaining equal marginal masses can be normalised
if positive.
Quantities in \eqref{eq:local} are affine in each of the four
couplings separately. Choose the components independently.

If any chosen coupling is irreducible, hold the others fixed.
For each four-cycle the product around the other three vertices
is doubly stochastic. Decompose each such product into permutation
matrices by the Birkhoff--von Neumann theorem. For completeness,
the support of a doubly stochastic matrix fulfils Hall's condition,
since any $r$ rows have mass $r$ in columns of mass at most one.
Subtract a supported permutation times the smallest of its entries,
then rescale the remainder if nonzero and repeat. The support
strictly decreases at each step. The three cycles
use the three distinct pairs of the fixed coupling. Explicitly, for a
pair marginal $U$ and a permutation matrix $P$,
$q-\tr(UP)$ is the total mass of triples on which that pair fails
the bijection represented by $P^{\mathsf T}$. Choosing the three
permutations independently in the three decompositions shows that
$L_I$ is an average of charges in \cref{lem:irreducible}, so is
at least three.

If all four components are matchings, use the $q$ rows at each vertex
as its list. Equating the two entries on an edge gives a perfect
matching of the lists. Thus we have a full matching cover of $K_4$. The triangle traces are integers; a positive one suffices.
Otherwise the following is the odd obstruction of Mudrock and
Sharbel \cite[Lemma 14]{MS}. Each cycle defect is the number of
moved points of a permutation, hence never one. If the sum were
less than three, two cycles would be perfect. Rename the colours
at each vertex so a perfect cycle has identity matchings along
all four edges. The two diagonal permutations are derangements
by triangle-freeness. The other perfect cycle identifies them
up to inversion, and the last defect is the number of moved
points of the square of one of them. A derangement on an odd
set has a cycle of odd length at least three, a contradiction.
\end{proof}

We deduce already that $L_I=3+o(1)$ and $T_I=o(1)$ for every $I$,
by \eqref{eq:corrected} and the fixed number of sets $I$.
Thus the first parity loss is forced even for general palettes.
The following refinement gives the structure needed for exactness.

\subsection{Rigidity on consecutive positions}
We need the equality case to within a total error $o(1)$ in counting
normalisation. An $o(q)$ error would not detect the three exceptional
labels. For a position $i$ order its incident entries by increasing
neighbour, omitting $i$ itself.
\begin{lemma}[Consecutive windows]\label{lem:window}
Let $q$ tend to infinity through odd integers. Suppose that on
a four-set $I$ the four independent triples have the same law in incident-position
order and that $L_I=3+o(1)$, $T_I=o(1)$. Their common coupling
in counting normalisation is within $o(1)$ in $\ell^1$ of a matching
array
\begin{equation}\label{eq:match}
 (z,pz,rpz)\qquad(z\in[q]),
\end{equation}
where $p$ consists of transpositions and one three-cycle and
$r=p$ or $p^{-1}$.
\end{lemma}
\begin{proof}
Use the same decomposition of the common coupling at all four
vertices and sample independently. Every outcome has nonnegative
excess $L_I+3T_I-3$, with expectation $o(1)$, and the expected
triangle sum is $o(1)$.

Suppose first that the irreducible component has probability bounded
away from zero along a subsequence. Conditioning on four copies of
it still gives $L_I=3+o(1)$ and $T_I=o(1)$. At one vertex choose
the three target permutations from the proof of
\Cref{lem:universal} with charge at most $3+o(1)$.
By \cref{lem:irreducible}, every marginal $U$ of this component
has $d(U):=q-\|U\|_F^2\ge1-o(1)$.
Doubly stochastic matrices are contractions on $\ell^2$, so for
any two of the four factors $U,V$ in a cycle product,
\[
 q-\tr\prod U_{C,v}\ge \tfrac12(d(U)+d(V)).
\]
Indeed split the cyclic product into two strings containing one
selected factor each and use Frobenius Cauchy--Schwarz. The three
cycle defects must therefore all be $1+o(1)$ and each $d(U)=1+o(1)$.
The last part of \cref{lem:irreducible} gives three half-block
marginals up to $o(1)$ in $\ell^1$. More precisely there is one
two-element set in each of the three layer alphabets, common to
the two marginals using that layer.

At every edge of a four-cycle the two exceptional sets at its
ends must coincide in the common edge alphabet. To check this,
replace the factors by their half-block models; this changes each
trace by $o(1)$ by telescoping, since every entry of a stochastic
product is at most one. For two adjacent model matrices $U,V$,
$U^t U=I-aa^t$ and $VV^t=I-bb^t$, with $a,b$ normalised differences
of unit vectors on the two exceptional sets. Hence
$\|UV\|_F^2=q-2+\langle a,b\rangle^2$. If the sets differ,
$|\langle a,b\rangle|\le1/2$; splitting the cycle into this pair
and the other pair gives defect at least $1+3/8$. This is impossible.
Since edge $ij$ in a consecutive window uses layers $j-1$ and $i$
in local numbering, all three exceptional sets coincide.
On this common set the three model matrices in any triangle restrict
to the same matrix with all four entries $1/2$. Its cube is itself
and has trace one. A triangle then has trace at least $1-o(1)$,
contrary to $T_I=o(1)$. The irreducible mixing weight tends to zero.

With probability $1-o(1)$ the four sampled arrays are consequently
matchings. For these arrays, both $T_I$ and $L_I+3T_I-3$ are
nonnegative integers. Since their expectations tend to zero, we have
$T_I=0$ and $L_I=3$ with probability $1-o(1)$. Call such an
outcome good. Fix three matching arrays at three positions that
admit a good completion. At the remaining vertex the three target
permutations come from the other three vertices, and the three
Hamming distances to them sum to three. Each is zero or at least
two, so two vanish and the third is three. Any two target pairs
specify the entire matching. There are thus at most three good
completions. Averaging over the first three positions, we can fix
their arrays so that the probability of a good fourth array is
$1-o(1)$. One of the at most three completions, say $J$, has
probability at least $1/3-o(1)$ under the original mixing law.
Four copies of $J$ form a good outcome, since otherwise the
probability of failure would be bounded away from zero.

Write $J$ as in \eqref{eq:match}, initially with arbitrary
permutations $p,r$. Numbering the four positions from zero, the
bad matchings $01,12,23$ are identities and $02,13,03$ are
$p,p^{-1}rp,rp$, respectively, directed from the lower position to the
higher. The triangle condition makes $p,r$ derangements. Directly comparing
the two paths between opposite vertices gives, for cycles
$0123,0132,0213$, the respective defects
\[
 d_H(r,p^{-1}),\qquad d_H(r,p),\qquad d_H(rp,pr).
\]
Indeed these compare $\mathrm{id}$ with $rp$, $p$ with $p^{-1}rp$,
and $(p^{-1}rp)p$ with $rp$. Here $d_H$ is Hamming distance,
invariant under composition on either side. Two defects must
vanish, so $r=p$ or $p^{-1}$; in either case the commutator defect
vanishes and exactly three labels are moved by $p^2$.
Since $p$ is a derangement, precisely the labels on cycles of
length at least three are moved by $p^2$. This proves the claimed
cycle structure of $J$.

We finish by quantifying concentration at $J$. Inserting a single
triple in place of one row of $J$ at one position, with the other
three positions fixed to $J$, gives three target tests, one per
cycle. For an ordinary row of $J$ all three pass. For an
exceptional row exactly one fails. For any triple $z$ define
$e(z)$ to be the fraction of its entries that are exceptional.
We claim that the sum of the numbers of failed tests, over the
four possible insertion positions, is at least
\begin{equation}\label{eq:four-cost}
 4e(z)+\1_{\{z\notin J\}}.
\end{equation}
For mixed rows the two cross-group pairs fail at each position.
For ordinary rows all three target pairs agree with $J$, so a row
outside $J$ fails at least one test at each insertion position.
For exceptional rows identify the exceptional set with
$\mathbb Z/3$, take $p$ to be $+1$ and $r$ to be $+\sigma$,
$\sigma=1$ or $2$. Write the row as $(a,a+s,a+s+t)$.
The two matrices below record total failures minus four, with row index
$s$ and column index $t$ in order $0,1,2$:
\begin{equation}\label{eq:table}
 \sigma=1:\quad
 \begin{pmatrix}4&4&5\\4&0&3\\5&3&8\end{pmatrix},
 \qquad
 \sigma=2:\quad
 \begin{pmatrix}6&6&4\\4&3&0\\6&4&3\end{pmatrix}.
\end{equation}
Here is an explicit calculation of the two matrices. Write
$u=(0,1,1+\sigma)$ and $v=(0,s,s+t)$ in $\mathbb Z/3$.
For each insertion position $i$ put $v_i=v$ and $v_j=u$ for
$j\ne i$. A cycle $C$ fails exactly when
\[
 \sum_{(a,b)\in\vec C}\big(v_a[\ell(a,b)]-v_b[\ell(b,a)]\big)
       \ne 0\pmod 3,
\]
where $\vec C$ is the directed edge set of its traversal and brackets
index the entries from zero. For example, with $\sigma=1$, $s=t=0$,
the three cycles give respectively $0,4,4$ failures over the four
insertions, so the first entry is $8-4=4$. For the cycles
$0123,0132,0213$ use, respectively, the closing sums
$-(1+\sigma),\sigma-1,0$ on the original rows, with an immaterial
simultaneous reversal of signs if the directions are reversed.
Changing the inserted row alters each sum by the change in its
outgoing entry minus that in its incoming entry. Counting nonzero
residues over the twelve tests and subtracting four gives each entry.
This gives \eqref{eq:table} and proves \eqref{eq:four-cost}.

Now condition on the other three sampled arrays being $J$, an
event of probability bounded away from zero, separately at each
insertion position. The expected nonnegative excess is still
$o(1)$ and so is the expected triangle sum. Thus insertion of
the original common coupling at each position gives total
$\sum_{v=0}^3 L_I^{(v)}=12+o(1)$. Apply \eqref{eq:four-cost}
and use $\sum_z L(z)e(z)=3$, where $L$ is that coupling.
It follows that $\sum_{z\notin J}L(z)=o(1)$. Since every first
marginal equals one, the $\ell^1$ distance to $J$ is twice this
mass. This proves the lemma.
\end{proof}

Apply \cref{lem:window} to every consecutive window of four
positions. In such a window all vertices do have the same law,
on the same three consecutive layers in order. Two overlapping
windows prescribe the same permutation on their common pair of
layers: the two candidate matrices differ by $o(1)$ in $\ell^1$,
whereas distinct permutation matrices have distance at least four.
Indeed, projection cannot increase the $\ell^1$ distance, and a common
pair of layers specifies its transition in both windows.
Consequently the exceptional set and ordinary transpositions
are common to all windows. For the corrected law $\widehat\mu$, the
probability that the triple on any particular window lies outside its
matching is $o(1)/q=o(h)$, since the matching was considered in
counting normalisation. A union bound over the $k-3$ windows gives
an error $o(h)$. Undoing the marginal correction costs only
$O(h^{3/2})$ in probability.
Specifically, there are standard permutations $P_s^\circ$
with $P_0^\circ=\mathrm{id}$ such that, writing
\begin{equation}\label{eq:R}
 U_s=(P_s^\circ)^{-1}\lambda_s(C),\qquad
 R=\Prb(U_0,\ldots,U_{m-1}\text{ are not all equal}),
\end{equation}
we have $R=o(h)$.

\section{An exact comparison of label distributions}\label{sec:local}
We now remove the $o(h)$ exceptional mass. No error independent of
the distance to a standard law can be discarded in this step.

Work in the coordinates $U_s$ of \eqref{eq:R}. The bad equation
for $i<j$ becomes
\begin{equation}\label{eq:gauge}
 U_i(C_j)=g_{ij}U_{j-1}(C_i),
 \qquad g_{ij}=(P_i^\circ)^{-1}P_{j-1}^\circ.
\end{equation}
Every map here preserves the two groups $O,E$. Write $\rho_s$
for the law of $U_s$, $w=m^{-1}\sum_s\rho_s$, and let $v$ be
the vector constant on each group with the same group totals as
$w$. Denote its values by $a$ on $O$ and $b$ on $E$.
Let $\nu$ be the law of a constant vector $(z,\ldots,z)$ with
$z\sim w$, and $\nu_0$ the analogous law with $z\sim v$.
The latter gives the standard density $G(b/a)$. Put
\begin{equation}\label{eq:X}
 d_s=\rho_s-v,\qquad X_0=\sum_s\|d_s\|_2^2,\qquad
 Z_s=\sum_{z\in E}d_s(z),\qquad \beta=b-a .
\end{equation}
We have $\sum_s Z_s=0$, $X_0=O(h^4)$, $|\beta|=O(h^2)$,
and all entries of $\rho_s,w,v$ are $h+O(h^2)$, by
\eqref{eq:marginal}. In the original layer alphabets the deviations
from $v$ are permuted copies of $d_s$. The cross term with $v-u$
in \eqref{eq:marginal} vanishes after summation, since
$\sum_s Z_s=0$. In fact if $d'_s$ denotes the corresponding permutation of $d_s$,
then $\sum_s\langle d'_s,v-u\rangle=\beta\sum_s Z_s=0$. Hence
\begin{equation}\label{eq:edge-exact}
 \tfrac12 X_0\le S(\mu)-S(\nu_0)
  =\tfrac12 X_0+\tfrac12\left\|\sum_s d'_s\right\|_2^2
 \le\tfrac{m+1}{2}X_0.
\end{equation}
Here $\mu$ now denotes the law of the row $(U_s)_s$ and the same
relations \eqref{eq:gauge} are used in all comparisons.

\begin{lemma}\label{lem:local}
Fix $k\ge4$ and consider any sequence of laws $\mu$ on $[q]^m$,
with $q$ odd tending to infinity, in the coordinates of
\eqref{eq:gauge} for standard permutations $P_s^\circ$.
Suppose $\|\rho_s-u\|_2=O_k(h^2)$ for each $s$, where $u$ is uniform,
and the probability $R$ of a nonconstant row is $o(h)$.
For the group-constant law $\nu_0$ and $X_0$ defined above,
\begin{equation}\label{eq:comparison}
 d(\mu)\le d(\nu_0)-(\tfrac12-O_k(h))X_0
                      -(1-o(1))h^3 R .
\end{equation}
\end{lemma}
\begin{proof}
All changes below mean the value at $\mu$ minus that at $\nu_0$.

\smallskip\noindent\textit{The diagonal comparison.}
For every nonempty graph $H$ of rank $r$,
\begin{equation}\label{eq:diagonal}
 |p_\nu(H)-p_{\nu_0}(H)|=O_k(h^{r-1}X_0).
\end{equation}
On constant rows the bad equations are bijections. On a connected
component of $l$ vertices the event is a sum over feasible root
colours $z$ of products of $l$ weights evaluated at permutations
of $z$. On $O$ the permutations are powers of the common
involution and on $E$ powers of a three-cycle. The feasible root
set is a union of whole groups, since a nonidentity power on
either group has no fixed points. Expand $w=v+(w-v)$.
The linear terms vanish as $w-v$ sums to zero on each group.
Terms with at least two deviations cost at most
$O_k(h^{l-2}\|w-v\|_2^2)$ by Cauchy--Schwarz. Other components
supply the corresponding powers of $h$ by leaf integration, and
$\|w-v\|_2^2\le X_0/m$. This proves \eqref{eq:diagonal}.

\smallskip\noindent\textit{Ranks at least four and three-edge forests.}
Couple $\mu$ to $\nu$ by picking a uniformly random entry of
the row and repeating it. The two rows differ with probability at
most $R$. Telescoping one vertex at a time and rooting a spanning
tree at that vertex gives
\[
 |p_\mu(H)-p_\nu(H)|=O_k(h^r R).
\]
For a forest, the conditional probability given any one row is
$h^r+O_k(h^{r+1})$ uniformly under all intermediate product laws:
integrate leaves using the marginal bounds $h\pm O_k(h^2)$.
To see this cancellation explicitly, let $F_i(z)$ be the conditional
probability of the event in a replacement at position $i$. Then
\[
 \left|\int F_i\,d(\mu-\nu)\right|
 =\left|\int(F_i-h^r)\,d(\mu-\nu)\right|
 \le 2R\sup_z|F_i(z)-h^r|=O_k(h^{r+1}R).
\]
This improves the estimate by a factor of $h$ for forests. Together with
\eqref{eq:diagonal}, the total absolute change for all graphs of
rank at least four and all three-edge forests is
$O_k(hX_0+h^4R)$.

\smallskip\noindent\textit{Two-edge forests.}
Put $\delta_0=\|v\|_2^2$. For every edge,
$\delta_e-\delta_0=\beta(Z_s+Z_t)+O(X_0)$, with $s,t$ its
two endpoint layers, by expanding their scalar product. In the
sum over disjoint pairs each edge occurs equally often.
Equation~\eqref{eq:edge-exact} and $|Z_s|\le\sqrt{3X_0}$ show
that their total change is $O_k(hX_0)$.

Indeed, the linear part is a multiple of
$\delta_0(S(\mu)-S(\nu_0))$, while each quadratic product is
$O_k(\beta^2X_0+X_0^2)$.

For two incident edges (a \emph{wedge}) condition on their common row.
A conditional
bad degree has the form
\[
 v(U_s)+d_t(gU_s),
\]
where $s$ is the layer at the common vertex, $t$ the layer at
the other end and $g$ is the appropriate group-preserving
bijection. Denote the two common layers by $s,s'$ and put
$I_s=\1_{\{U_s\in E\}}$. In the sum of the products of the two
$v$ terms use $v(U_s)=a+\beta I_s$.
Every layer occurs once among the edges incident with each vertex;
every incidence occurs $k-2$ times in the wedge sum. The linear
changes therefore cancel by $\sum_s Z_s=0$.
For the quadratic part use
$\E I_s I_{s'}=(\E I_s+\E I_{s'})/2+O(R)$, giving in total
$O_k(\beta^2R)$.

For a cross term replace $v(U_{s'})$ by $v(U_s)$ in front of
$d_t(gU_s)$, at cost at most $|\beta|\|d_t\|_\infty R=O(h^4R)$.
The resulting expectation is
\begin{align*}
 \sum_z\rho_s(z)v(z)d_t(gz)
 &=\sum_z v(z)^2d_t(gz)+\sum_z d_s(z)v(z)d_t(gz)\\
 &=(b^2-a^2)Z_t+O_k(hX_0).
\end{align*}
Here the first sum uses preservation of $E$ and $O$ by $g$ and
$\sum_z d_t(z)=0$. The second is at most
$\|v\|_\infty\|d_s\|_2\|d_t\|_2$ in absolute value.
Again every opposite-end layer occurs equally often, so the first
terms sum to zero. Products of two $d$ terms cost $O_k(hX_0)$
by Cauchy--Schwarz and the marginal bounds. Thus all two-edge
forests together change by $O_k(hX_0+h^4R)$.

\smallskip\noindent\textit{Triangles.}
On the standard template every triangle is impossible. Indeed, in
the $Y$ coordinates of \cref{sec:pal} the two edges to the largest
position force the same value at the two smaller positions, contrary
to their edge. The triangle terms therefore change by $-\tau$.
Every positive term containing a triangle other than a triangle
itself is bounded by $O_k(h)\tau$ in total, by the core bound
of \cref{lem:core-extension}; other negative terms containing a triangle
can be dropped. In this step it suffices to consider ranks at most
three, since the others have already been counted.

\smallskip\noindent\textit{Four-cycles.}
These are the remaining edge sets of rank three. First compare
$\mu$ to $\nu$. Write $\Delta=\mu-\nu$; then
$\|\Delta\|_1\le2R$. Expand a four-cycle probability in the four
row measures about $\nu$. Terms involving at least two $\Delta$'s
are $O_k(h^2R^2+hR^3+R^4)=o(h^3R)$: with $j$ fixed rows integrate
the other $4-j$ along edges attached to fixed rows. The notation
here and below means a bound by a coefficient tending to zero
times $h^3R$, also when $R=0$.

For a linear term, fix an inserted row $z$ at one position, the
other three rows being diagonal. The two edges at the inserted
position and one further edge determine the three other labels
uniquely. The last edge tests a bijection between the two
entries used at the inserted position. A successful test has
weight $h^3+O_k(h^4)$, the product of three entries of $w$,
and a failed one has weight zero.
The integrated $O_k(h^4)$ error against $\Delta$ is $O_k(h^4 R)$.

For any four-set, let $f_i(z)$ count failed tests of the three
cycles at insertion position $i$, and let $e_i(z)$ be the fraction
of the three used entries in $E$. On diagonal rows
$f_i(z)=e_i(z)$, with value zero on $O$ and one on $E$.
Indeed, writing the four positions in increasing order as
$u_0,u_1,u_2,u_3$, the three exceptional cycle sums in the
$Y$ coordinates are, up to signs,
$\sigma_{u_1-1}+\sigma_{u_2-1}$,
$\sigma_{u_1-1}-\sigma_{u_2-1}$ and $0$, where
$\sigma_j\in\{1,-1\}$ is the step on $E$. Exactly one is nonzero.
For any row $f_i(z)\ge e_i(z)$: mixed groups fail the two
cross-group tests, and on $E$ the three target equations are
inconsistent. To see the latter, the two equations satisfied by
a diagonal exceptional row join all three entries, and on $E$
are translations, hence uniquely determine the third difference,
which fails its target. On a consecutive window \eqref{eq:four-cost}
further gives, in the present coordinates,
\[
 \sum_{i\text{ in window}}(f_i(z)-e_i(z))
 \ge\1_{\{\text{its three consecutive entries are not all equal}\}}.
\]
Indeed, on a window starting at $a$ the three original entries are
\[
 \big(P_a^\circ z_a,\ p_aP_a^\circ z_{a+1},\
                  p_{a+1}p_aP_a^\circ z_{a+2}\big).
\]
This triple belongs to the matching in \eqref{eq:match} exactly when
$z_a=z_{a+1}=z_{a+2}$. Each $P_s^\circ$ preserves the exceptional
set. Thus both the tests and the fraction $e_i$ agree with those in
\eqref{eq:four-cost}. Every nonconstant row fails at least one such
window.

In the sum over all four-sets and all positions, each layer occurs
equally often in $e_i$: every incident edge is used in exactly
$\binom{k-2}{2}$ four-sets. Hence the integral of their sum against
$\Delta$ is zero by the definition of $w$. The integral of the
sum of $f_i-e_i$ against $\nu$ is zero and that against $\mu$ is at
least $R$. The constant term in the number of successes cancels
against $\Delta$. In fact the linear contribution from all four-cycles is
\[
  -h^3\int\sum_{\substack{|I|=4\\i\in I}}f_{I,i}(z)\,d\Delta(z)
    +O_k(h^4R)\le -h^3R+O_k(h^4R),
\]
where the extra subscript indicates the four-set. Consequently the total four-cycle change is
at most $-(1-o(1))h^3 R+O_k(h^2 X_0)$, including
\eqref{eq:diagonal}.

Finally combine these estimates with the negative edge contribution
from \eqref{eq:edge-exact}. The remaining triangle contribution is
nonpositive. This proves \eqref{eq:comparison}.
\end{proof}

\begin{proof}[Proof of the odd formula in \cref{thm:main}]
For every sufficiently large odd $q$, the desired density is the
maximum over label laws by \cref{lem:partition} and the argument
following it. If this maximum exceeded $\sup_{x\ge0}G(x)$ for
arbitrarily large odd $q$, choose maximising laws along such a
sequence. By the preceding sections, passing to a subsequence gives
\eqref{eq:R} with $R=o(h)$ and the hypotheses of \cref{lem:local}.
It follows that $d(\mu)\le G(b/a)$, a contradiction. The construction
in \cref{sec:pal} gives the reverse bound. The same argument applied to
any sequence of maximising label laws shows that for sufficiently large
odd $q$ each is supported on a standard template with group-constant
weights: otherwise one of $X_0$ and $R$ would be positive in
\eqref{eq:comparison}, giving a strict loss.
\end{proof}

\section{The weight on the three exceptional labels}\label{sec:weight}
\begin{proof}[Completion of the proofs of \cref{thm:main,cor:loss}]
To justify that the maximum over finite $x$ is attained, one can
first include the endpoint $x=\infty$, corresponding to $a=0$.
Its value is $3k/3^k<1$ whereas $G(1)\to1$.
Any maximiser of the one-variable family now gives a maximising
label law by the equality just proved. It satisfies
\eqref{eq:budget} and \eqref{eq:marginal}, so
$a,b=h+O_k(h^2)$ and $x=b/a=1+O_k(h)$.

Here are the derivative calculations, with formal series truncated
at degree $k$ in $z$. Put
\[
 H(t)=\tfrac12\log(2e^t-1)=t-\tfrac12t^2+O(t^3),
 \quad J(t)=\log(1+3te^t)-3H(t)=-t^4/8+O(t^5).
\]
The logarithm of the generating function in \eqref{eq:egf} is
\[
 L(z,x)=(q-3)H(az)+3H(bz)+J(bz).
\]
The linear coefficient is one, and
\[
 (q-3)a^2+3b^2=h+3(1-3h)(x-1)^2
                   \frac{h^2}{(1+3h(x-1))^2}.
\]
For every $j\ge3$, $(q-3)a^j+3b^j=h^{j-1}+O_k(h^j)$
on $[1/2,3/2]$, with the same bound for the first two derivatives
of the remainder. These rational expansions give, uniformly there,
\[
 G''(x)=-6A h^2+O_k(h^3).
\]
Indeed $\partial_x^2 L=-3h^2 z^2+O_k(h^3)$,
$\partial_x L=O_k(h^2)$, and $\exp L=e^z+O_k(h)$ coefficientwise.
At $x=1$ the derivatives of the first two $H$ terms cancel
exactly, since $(q-3)a'+3b'=0$ and $a=b=h$. Thus
\[
 \partial_x L(z,1)=-\tfrac12 h^4 z^4+O_k(h^5),
 \qquad G'(1)=-12\binom{k}{4}h^4+O_k(h^5).
\]
Strict concavity on this interval and the localisation of every
maximiser prove the uniqueness and root assertion in
\Cref{thm:main}. The mean value theorem gives
\eqref{eq:xstar}; Taylor expansion with the uniform second derivative
bound gives \eqref{eq:gain}. More explicitly, $2\binom{k}{4}/A=a_k$
and the change is $(12\binom{k}{4}a_k-3Aa_k^2)h^6+O_k(h^7)$.
Equation~\eqref{eq:loss} follows from the comparison of the two
generating functions in \cref{sec:pal}. Combining this with
\eqref{eq:first-coefficients} gives \eqref{eq:asymptotic}.
\end{proof}

\subsection{Small uniformities}
For $k=4,5,6$ direct substitution in \eqref{eq:W} gives, respectively,
\begin{align*}
 G(1)&=B_4(q)-3h^4,\\
 G(1)&=B_5(q)-15h^4+42h^5,\\
 G(1)&=B_6(q)-45h^4+297h^5-519h^6.
\end{align*}
The coefficients of the first weight gain in \eqref{eq:gain} are
$2,30,180$, respectively. Combining the lower bound $G(1)$ with
\cref{thm:general} gives explicit two-sided bounds for odd $q$ in
its stated ranges, even without a threshold for \cref{thm:main}.

In uniformity four, reducing the weight on the three-cycle improves
the construction for \emph{every} odd $q\ge5$. To see this, write
$n=q-3$ and put $y=3x/(n+3x)$ for the total exceptional mass.
Conditioning on the number of exceptional positions in \eqref{eq:W}
gives
\begin{align*}
 \Psi(y)={}& B_4(n)(1-y)^4+4B_3(n)y(1-y)^3
            +4(1-1/n)y^2(1-y)^2\\
           &+\tfrac43 y^3(1-y)+\tfrac4{27}y^4.
\end{align*}
Substitution gives $\Psi'(3/q)=-4/q^3$. For example, when $q=5$
the rational choice $y=72/125$ gives
$\Psi(y)=569493361/1953125000>182/625=\Psi(3/5)$.

In uniformity five, still writing $n=q-3$,
\[
 W(x)=P_5(n)+15xP_4(n)+60x^2P_3(n)+90x^3P_2(n)+60nx^4+15x^5.
\]
In this case the required root is the unique one
in $[1/2,3/2]$ of
\begin{align*}
 0={}&7x^4+(20q-96)x^3+(18q^2-198q+540)x^2\\
 &+(4q^3-84q^2+552q-1164)x
       -4q^3+66q^2-370q+699 .
\end{align*}
This follows by dividing $(n+3x)W'(x)-15W(x)$ by $-15n$.

\subsection{Algebraic degrees}
King, Piga, Sales and Sch\"ulke~\cite{KPSS} obtained irrational uniform
Tur\'an densities for finite families of $3$-graphs via palette
Lagrangians. In our setting a single suspension suffices in each of
the next three uniformities. The degree bound following
\cref{thm:main} is attained by the density itself, as we now show.

\begin{corollary}\label{cor:degree}
In each column of the following table, for every sufficiently large
\emph{odd} $q$ in the indicated residue class, the degree of
$\pi_{\mathrm u}^{(k-2)}(S_F^{(k)})$ over $\mathbb Q$ is $k-1$.
\[
\begin{array}{c|ccc}
 k&4&5&6\\ \hline
 \text{condition on }q&q\equiv0\pmod7&q\equiv2\pmod5&q\equiv5\pmod7\\
 \text{degree}&3&4&5
\end{array}
\]
\end{corollary}
\begin{proof}
Let $p$ be the modulus in the relevant column and let $n=q-3$.
For these three values of $k$ the polynomial
\[
 R(x)=-\frac{(n+3x)W'(x)-3kW(x)}{3kn}
\]
has integral coefficients. Indeed $n$ divides $P_j(n)$ for $j\ge1$;
after grouping the coefficient of $x^i$ it is
\[
 [x^i]R(x)=
 \binom{k-1}{i}\left(
 \alpha_i\frac{P_{k-i}(n)}n-\frac{\alpha_{i+1}}{3}P_{k-i-1}(n)
 \right)\qquad (0\le i<k).
\]
Its leading coefficient is $2k-3$, a unit modulo $p$.
Reduce $R$ modulo $p$ and make it monic, calling the result $f$.
The table gives $f$ and the remainder $v$ of
$W(x)/(n+3x)^k$ modulo $f$, computed in $\mathbb F_p[x]/(f)$.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$k$ & $f$ & $v$\\
\midrule
4 & $x^3-2x^2+x+3$ & $2x^2+x+3$\\
5 & $x^4+2x^3-2x^2-2x-2$ & $-2x^3-2x^2-2x+2$\\
6 & $x^5-2x^4-2x^3+x+3$ & $2x^4+2x^3-2x^2+2x-1$\\
\bottomrule
\end{tabular}
\end{center}
We give the modular calculations to verify irreducibility. The cubic has no
root in $\mathbb F_7$. For $k=5,6$, respectively, the remainders of
$x^{p^2}-x$ are
\[
 2x^3+2,\qquad 2x^4+3x^3-3x^2-3x-3.
\]
Each has gcd one with its $f$, ruling out all factors of degree one
or two. Hence each $f$ is irreducible, and so is $R$ over $\mathbb Q$.
The entries $v$ can be checked by multiplying by $(n+3x)^k$ and
reducing modulo $f$. Since $v$ is nonconstant, in degrees three
and five it generates the residue field over its prime field.
In degree four the coefficient matrix of $1,v,v^2,v^3$ in the power
basis has determinant $3$ modulo $5$; indeed
$v^2=-2x^3-x^2+2x-1$ and $v^3=2x^3-2x^2+1$ modulo $f$.
Thus in all cases $1,v,\ldots,v^{k-2}$ are linearly independent.

If the analogous powers of $G(x_*)$ satisfied a rational relation,
clear denominators and divide by the common gcd of its coefficients.
Multiplying by $(n+3x_*)^{k(k-2)}$ gives a polynomial vanishing at
$x_*$. It is divisible by $R$ over $\mathbb Q$, and division by
the monic normalisation of $R$ uses only denominators prime to $p$.
Reduction modulo $p$, followed by division by the invertible factor
$(n+3x)^{k(k-2)}$, gives a nontrivial relation among the powers of
$v$, a contradiction.
\end{proof}

\section{Uniform marginals and full matching covers}\label{sec:DP}
There are two natural restrictions of the counting problem. The
first keeps the joint distribution arbitrary but forces its marginals
to be uniform. The second allows unrelated matchings between pairs of
lists. The two restrictions have the same optimum for large $q$.

\begin{corollary}\label{cor:unimarg}
For fixed $k\ge4$ and all sufficiently large $q$, the maximum of the
success probability in \eqref{eq:labels} over all laws on $[q]^m$
with uniform one-dimensional marginals is $B_k(q)$ for even $q$ and
$G(1)=W(1)/q^k$ for odd $q$.
\end{corollary}
\begin{proof}
The two constructions with uniform weights attain these values.
The even upper bound follows from \cref{thm:general}. For odd $q$
consider a sequence of such laws of density at least $G(1)$. All
their conditional bad degrees are $h$ and $t=0$. Hence
\cref{lem:penalty} and \eqref{eq:loss} imply \eqref{eq:budget}
directly, without maximising the weights. No marginal correction is
needed. The argument of \cref{sec:windows} uses only this bound and
the uniform marginals and therefore gives \eqref{eq:R} with $R=o(h)$.
In \cref{lem:local} we have $\rho_s=u$ for all $s$, so $a=b=h$ and
$X_0=0$. Thus $d(\mu)\le d(\nu_0)=G(1)$ for all sufficiently large
indices. A sequence of strict counterexamples is impossible.
\end{proof}

We now turn to arbitrary matching covers. Here integrality permits
a shorter proof: equality of the local cycle counts is forced before
we identify the common permutation.

\begin{proof}[Proof of \cref{thm:DP}]
Choose one colour from each list independently and uniformly.
For an edge $e$ let $B_e$ be the event that the chosen pair belongs
to the specified matching. Then $M=h$ and $p(T)=h^{|T|}$ for each
forest $T$, by integrating leaves. Hence $\cL=B_k(q)$ by
\Cref{lem:polynomial}, without any forbidden-tournament assumption.
By \cref{prop:closure} the success probability $d$ satisfies
\[
 d\le B_k(q)-(1-N_kh)\tau-(1-8N_kh)\omega.
\]
For $q\ge8N_k$ this is at most $B_k(q)$, attained for even $q$ by
\eqref{eq:involution}. When $k=5$, \cref{lem:k5-closure} below
suffices for $q\ge10$, since
$15/(2q)+241/(10q^2)\le991/1000$ and $4/q\le2/5$.

Let $q$ now be odd and let the cover maximise $d$. The construction
with the same perfect matching $y_j=p^{-1}y_i$ on all edges, where
$p$ has one three-cycle and otherwise transpositions, gives $G(1)$.
By \eqref{eq:loss} and the last bound we obtain
\[
 q^3\tau=O_k(1/q),\qquad q^4\omega\le D+O_k(1/q).
\]
Both quantities are nonnegative integers: a triangle contributes its
number of consistent choices and a four-cycle contributes $q$ minus
its number of consistent choices. Thus for large $q$ all triangle
counts vanish and $q^4\omega\le D$. For each four-set the matching
case of \cref{lem:universal} gives a loss of at least three. To see
the correspondence, use as the three entries at a vertex its list
colour transported to each of the three incident edge alphabets,
so that matched colours have equal images. Summing over four-sets
forces equality on every one of them. On each four-set exactly two
cycles have zero loss and the third has loss three, since the number
of points moved by a permutation is never one.

Choose a root vertex $0$. Rename the colours so that all matchings
incident with $0$ are identities. For distinct nonroot vertices $i,j$
write $p_{ij}$ for the matching directed from $i$ to $j$, so that
$p_{ji}=p_{ij}^{-1}$. Every $p_{ij}$ is a derangement by the triangle
through $0$. For three distinct nonroot vertices $a,b,c$ write
$A'=p_{ab}$, $B'=p_{bc}$ and $C'=p_{ac}$. The three cycles through
$0,a,b,c$, taken in the orders $0abc$, $0acb$, $0bac$, are
perfect precisely according to the following tests:
\[
 B'A'=\mathrm{id},\qquad (B')^{-1}C'=\mathrm{id},\qquad
 C'(A')^{-1}=\mathrm{id},
\]
respectively. Two tests hold. Thus $A',B',C'$ agree up to inversion,
and the failed test has the same number of moved points as $(A')^2$.
It follows that $A'$ has a single three-cycle and all its other
cycles are transpositions.

Any two incident edges of the complete graph off the root lie in a
common triangle, and disjoint edges are linked by an edge incident
with both. There is consequently a single permutation $p$ with all
$p_{ij}\in\{p,p^{-1}\}$. Direct $ij$ towards $j$ when $p_{ij}=p$.
A directed triangle would have product $p^3$ and hence three fixed
points on the exceptional set, which is impossible. A tournament
without directed triangles is transitive: $i\to j\to l$ implies
$i\to l$. In the resulting order all forward nonroot matchings are
$p$. Place the root first and change its colour variable from $z$
to $p^{-1}z$; all forward matchings are then $p$. The count in
\Cref{sec:pal}, with $p$ replaced by $p^{-1}$, gives exactly $W(1)$.

Finally, a polynomial agreeing eventually with the dual DP colour
function would agree with $P_k$ at infinitely many even integers
and hence identically. This contradicts \eqref{eq:loss} on odd
integers.
\end{proof}

\section{Further remarks}\label{sec:questions}
The argument for odd $q$ uses asymptotic stability on four positions.
Finding an effective threshold for the odd formula, or the smallest
threshold for either parity, remains a natural problem. Small odd
parameters can exhibit different behaviour. For $q=3$ take the
permutation interchanging two labels and fixing the third. Give the
two exchanged labels weight $y$ each and the fixed label weight
$1-2y$, where $0\le y\le1/2$, and use $\lambda_s=p^s$.
After the substitution leading to \eqref{eq:involution}, a successful word uses at most one of
the exchanged labels and the fixed label occurs at most once. Thus
its density is
\[
 2\big(y^k+k(1-2y)y^{k-1}\big)
    =2y^{k-1}\big(k-(2k-1)y\big).
\]
Differentiation gives a maximum at $y=(k-1)/(2k-1)$, proving
\[
 \pi_{\mathrm u}^{(k-2)}(S_F^{(k)})
 \ge 2\left(\frac{k-1}{2k-1}\right)^{k-1}\qquad(\chi(F)=4).
\]
For $k=4$ this gives $54/343>4/27$, the value on the right being
the uniform three-cycle count. Determining the density for this
base chromatic number remains open in the present argument.

Two other questions arise from the formula. Does the bound $k-1$ on
the algebraic degree occur for infinitely many $q$ in every fixed
uniformity $k\ge4$? And can the matching-cover argument be made
sharp for every even $q$, as asked in \cite[Question~4]{MS}?

\appendix
\section{Explicit bounds in uniformities four, five and six}\label{sec:appendix}
For each of the three claims in \cref{thm:general}, suppose for a
contradiction that an admissible palette has density greater than
$B_k(q)$. Apply \cref{lem:free,lem:weights} to its pair closure.
By \eqref{eq:b4}--\eqref{eq:b6}, $B_k(q)>1-Ah$ in the corresponding
range. We thus have
\begin{equation}\label{eq:appM}
 h\le M=k(1-d)<kAh.
\end{equation}
It suffices to derive a contradiction in each case, since for even $q$
the lower bound is already given by \eqref{eq:involution}.

\subsection{Four positions}\label{sec:k4}
Put $I_j=\sum_{|H|=j}p(H)$. Let $K$ and $P$ be the sums of $p(H)$ over
the four spanning stars and twelve spanning paths of $K_4$, respectively.
\begin{lemma}[Forest domination]\label{lem:forest}
If all conditional defects are at most $M\le1/3$, then
\begin{equation}
 d\le1-S+I_2-K-\frac34P.
 \label{eq:forest}
\end{equation}
\end{lemma}

\begin{proof}
Let $\tau$ be the sum of the four triangle-intersection probabilities,
and let $C$ be the sum of the three four-cycle-intersection probabilities.
The twenty three-edge sets are four triangles and sixteen spanning trees:
\[
 I_3=\tau+K+P.
\]
The fifteen four-edge sets are twelve triangles with a pendant
edge and three four-cycles. For each triangle, its three pendant
extensions have total probability at most $3M$ times the triangle
probability, by integrating out the fourth colour. Hence
\[
 I_4\le3M\tau+C.
\]
Each four-cycle contains four spanning paths. Its intersection
probability is at most the average of their probabilities.
Every spanning path closes to exactly one four-cycle, so $C\le P/4$.
Finally $I_5\ge I_6$. Exact inclusion--exclusion now gives
\[
 \begin{split}
 d&=1-S+I_2-I_3+I_4-I_5+I_6\\
  &\le1-S+I_2-K-\tfrac34P-(1-3M)\tau,
 \end{split}
\]
which implies the claim.
\end{proof}

The next lemma keeps every error proportional to $t$ after
\Cref{lem:variance} is applied. This proportionality is what permits an
exact upper bound.

\begin{lemma}[Forest moment estimates]\label{lem:moments}
Suppose $h\le M$ and $0\le f_e^v\le M$. With $t=S-6h$ and $V$
as in \eqref{eq:variance},
\begin{align}
 I_2&\le15h^2+5ht+\frac54V, \label{eq:I2}\\
 K&\ge4h^3+2h^2t-\left(h+\frac M3\right)V, \label{eq:K}\\
 P&\ge12h^3+6h^2t-(2h+M)V. \label{eq:P}
\end{align}
\end{lemma}

\begin{proof}
Set $\varepsilon_e^v=f_e^v-h$ and
$\Delta_e=\delta_e-h=\E\varepsilon_e^v$.
Thus $|\varepsilon_e^v|\le M$ and $\sum_e\Delta_e=t$.
Let
\[
 Q_{\rm adj}
 =\sum_{v=0}^3\
   \sum_{\substack{\{e,f\}\subseteq E(K_4)\\e\cap f=\{v\}}}
       \E(\varepsilon_e^v\varepsilon_f^v).
\]
Every directional residual appears in two summands. Consequently
$|Q_{\rm adj}|\le V$ by $2|xy|\le x^2+y^2$.

For adjacent edges, conditional independence gives the product
of the corresponding conditional defects; for disjoint edges,
the bad events are independent. Expanding around $h$ yields
\[
 I_2=15h^2+5ht+Q_{\rm adj}
             +\sum_{\{e,f\}:e\cap f=\varnothing}\Delta_e\Delta_f.
\]
The final sum is at most $\frac12\sum_e\Delta_e^2\le V/4$,
because each edge has two endpoints. This proves \eqref{eq:I2}.

For a star with centre $v$, integrate its leaves to obtain
$\E\prod_{e\ni v}f_e^v$. In the sum over the four centres,
every edge occurs twice. Expansion gives
\[
 K=4h^3+2h^2t+hQ_{\rm adj}
      +\sum_v\E\prod_{e\ni v}\varepsilon_e^v.
\]
For $|x|,|y|,|z|\le M$,
$|xyz|\le M(x^2+y^2+z^2)/3$.
Hence the final sum has absolute value at most $MV/3$,
proving \eqref{eq:K}.

Consider a path $a-b-c-d$, where these letters are the four
coordinate indices. Integrating out its leaves gives
\[
 p(ab,bc,cd)=
 \E\bigl[\1_{B_{bc}}f_{ab}^{b}(C_b)f_{cd}^{c}(C_c)\bigr].
\]
Expanding the two outer factors shows that this is
\begin{align*}
 h^3&+h^2(\Delta_{ab}+\Delta_{bc}+\Delta_{cd})\\
 &+h\left(
 \E\varepsilon_{ab}^{b}\varepsilon_{bc}^{b}
 +\E\varepsilon_{cd}^{c}\varepsilon_{bc}^{c}\right)
 +\E\bigl[\1_{B_{bc}}\varepsilon_{ab}^{b}(C_b)
                              \varepsilon_{cd}^{c}(C_c)\bigr].
\end{align*}
For arbitrary functions $r,s$, Cauchy--Schwarz and the two
conditional degree bounds imply
\[
 \bigl|\E[\1_{B_{bc}}r(C_b)s(C_c)]\bigr|
 \le M\|r\|_2\|s\|_2
 \le\frac M2(\|r\|_2^2+\|s\|_2^2).
\]
Among the twelve spanning paths, each edge appears six times,
each adjacent edge pair appears twice, and each directional
residual appears twice as an outer-edge factor.
Summing the expansion therefore gives
\[
 P\ge12h^3+6h^2t+2hQ_{\rm adj}-MV,
\]
which proves \eqref{eq:P}.
\end{proof}

\begin{proposition}[Exact defect-excess penalty]\label{prop:penalty}
Suppose the auxiliary digraph is $T_{q+1}$-free and
$h\le M\le1/3$ bounds all conditional defects. Then
\begin{align}
 d\le b_4(h)
 &-\left(1-5h+\frac{13}{2}h^2\right)t\nonumber\\
 &+\left(\frac54+\frac52h+\frac{13}{12}M\right)V.
 \label{eq:pre-penalty}
\end{align}
If in addition $M\le24h$, then
\begin{equation}
 d\le b_4(h)-\gamma_qt,\qquad
 \gamma_q=1-\frac{1205}{q}-\frac{54707}{2q^2}.
 \label{eq:k4-penalty}
\end{equation}
\end{proposition}

\begin{proof}
Substitute \eqref{eq:I2}--\eqref{eq:P} into \eqref{eq:forest}.
This gives \eqref{eq:pre-penalty}.
By \cref{lem:variance}, $V\le40Mt$.
For $M\le24h$ the coefficient of $V$ is at most
$5/4+(57/2)h$, and consequently its total contribution is at most
$(1200h+27360h^2)t$.
Subtracting this from the negative coefficient of $t$ gives
\eqref{eq:k4-penalty}.
\end{proof}

When $q\ge1300$, \eqref{eq:appM} gives $M<24h<1/3$. Also
$\gamma_q\ge\gamma_{1300}=192293/3380000>0$. Since $t\ge0$,
\eqref{eq:k4-penalty} contradicts $d>B_4(q)$.

\begin{proposition}\label{prop:coupling}
Let $\mu$ be a probability law on $[q]^3$ with uniform one-dimensional
marginals, and let $\Phi_q(\mu)$ be the probability of
\eqref{eq:labels} for independent samples with these coordinates as
labels. For $q\ge3$, $\Phi_q(\mu)\le B_4(q)$, with equality attainable
for even $q\ge4$. For odd $q\ge7$ the optimal value is $B_4(q)-3h^4$.
\end{proposition}
\begin{proof}
Every conditional defect is $h$, so $S=6h$, $I_2=15h^2$, $K=4h^3$
and $P=12h^3$. Retaining $C=P/4-\omega$ in the proof of
\Cref{lem:forest} gives
\[
 \Phi_q(\mu)\le B_4(q)-(1-3h)\tau-\omega.
\]
This proves the first assertion. If $q$ is odd, \cref{lem:universal}
on these four positions gives $\omega+3h\tau\ge3h^4$.
For $q\ge7$, $1-3h\ge3h$, giving the stated bound. Equality in the
respective cases follows from \cref{rem:fourperm}.
\end{proof}

Equivalently, if $Z$ counts the six failed tests, then for $q\ge3$
\[
 \E\left[\binom{Z-1}{2}\1_{\{Z\ge3\}}\right]\ge13h^3.
\]
Indeed $\Phi_q(\mu)=1-\E Z+\E\binom Z2-
\E[\binom{Z-1}{2}\1_{\{Z\ge3\}}]$ by checking each possible $Z$.
For odd $q\ge7$ the right-hand side improves to $13h^3+3h^4$.

\subsection{Five positions}\label{sec:k5}
We sharpen both the closure estimate and the forest functional.

\begin{lemma}[Five-coordinate closure bound]\label{lem:k5-closure}
If all conditional bad degrees are at most $M\le1$, then
\begin{equation}
 d\le\cL-
 \left(1-\tfrac{15}{2}M-\tfrac{241}{10}M^2\right)\tau
 -(1-4M)\omega.
 \label{eq:k5-closure}
\end{equation}
\end{lemma}
\begin{proof}
The only bipartite cyclic graphs with a negative sign in
inclusion--exclusion are the 60 four-cycles with a pendant edge.
Fix such a graph, with cycle $C$, pendant edge $uv$, and pendant
vertex $v$. It has four spanning trees, obtained by deleting
one edge of $C$. Integrating $C_v$ shows that its difference
$\overline p(H)-p(H)$ is
\[
 \E\left[f_{uv}^{u}(C_u)
       \left(\tfrac14\sum_{P\text{ spanning path of } C}\1_{E_P}-\1_{E_C}\right)\right]
 \le M\omega_C.
\]
The factor in parentheses is pointwise nonnegative. There are
four possible attachments of the fifth vertex to any cycle,
so the total difference is at most $4M\omega$. The four-cycle
summands themselves contribute $-\omega$. All other positive
bipartite cyclic differences are nonpositive and may be discarded.

Every positive non-bipartite summand contains a triangle.
Indeed, a triangle-free graph on five vertices with an even
number of edges is bipartite: the only possible odd cycle is
a chordless five-cycle, and any extra edge creates a triangle.
The positive non-bipartite graphs have the following counts:
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
Number of edges & Rank three & Rank four\\
\midrule
4&70&0\\
6&5&195\\
8&0&45\\
10&0&1\\
\midrule
Total&75&241\\
\bottomrule
\end{tabular}
\end{center}
For four edges these are a triangle and one of its seven extra
edges. For six edges there are $\binom{10}{6}=210$ graphs;
10 are $K_{2,3}$, 5 are $K_4$ with an isolated vertex, and the
remaining 195 are connected and contain a triangle. The last
two rows are immediate. The fact that a triangle-free
six-edge graph on five vertices is $K_{2,3}$ follows from
the equality case of Mantel's theorem.

For each graph $H$ in a fixed rank class, average
\eqref{eq:triangle-extension} over all of its triangles.
The family is invariant under permutations of the five
vertices, so each of the ten possible triangles receives the
same total weight. A class of $s$ graphs of rank $r$ therefore
contributes at most $(s/10)M^{r-2}\tau$. The two columns give
$(15/2)M\tau+(241/10)M^2\tau$. The triangle summands themselves
give $-\tau$, and all other negative non-bipartite summands
may be discarded. This proves the lemma.
\end{proof}

Let $\mathcal S_3$ assign weight $3/4$ to every three-edge path and weight
one to each other three-edge forest in $K_5$. Let $\mathcal S_4$ assign
weight one to each spanning star and weight $7/12$ to each
other spanning tree of $K_5$. We use the same notation for
the corresponding weighted sums of intersection probabilities.

\begin{lemma}[Positive forest representation in five coordinates]
\label{lem:k5-forests}
We have
\begin{equation}
 \cL=1-S+I_2-\mathcal S_3+\mathcal S_4,
 \label{eq:k5-functional}
\end{equation}
where $I_2=\sum_{|H|=2}p(H)$. The total weights of $\mathcal S_3,\mathcal S_4$
are $95,75$, respectively. If $h\le M$ bounds the conditional
bad degrees, then
\begin{align}
 I_2&\le45h^2+9ht+\tfrac94V,\label{eq:k5-I2}\\
 \mathcal S_3&\ge95h^3+\tfrac{57}{2}h^2t-57MV,\label{eq:k5-T3}\\
 \mathcal S_4&\le75h^4+30h^3t+195M^2V.\label{eq:k5-T4}
\end{align}
\end{lemma}
\begin{proof}
At rank three the forest sum has negative sign, and averaging
the four-cycle terms subtracts $1/4$ of each path's negative
weight. There are 110 three-edge forests and 60 paths, giving
total weight $110-60/4=95$.

At rank four, the connected bipartite graphs on five vertices
are 125 trees, 60 four-cycles with a pendant edge, and 10 copies
of $K_{2,3}$, with signs $+,-,+$. A spanning star is contained
in none of the latter two families, and has coefficient one.
Every other tree has bipartition sizes two and three. It is
contained in a unique $K_{2,3}$ and in two of the cycle-pendant
graphs. A cycle-pendant graph has four spanning trees, and
$K_{2,3}$ has twelve: of the fifteen ways to delete two of its
six edges, precisely three isolate a degree-two vertex.
Thus each nonstar tree has coefficient
\[
 1-\frac24+\frac1{12}=\frac7{12}.
\]
There are five stars and 120 other trees, so the total weight
is $5+120\cdot7/12=75$. This proves \eqref{eq:k5-functional}.

For \eqref{eq:k5-I2}, expand each two-edge intersection around
$h$. Adjacent edge pairs contribute products of conditional residuals,
whose total absolute value is at most $3V/2$. Disjoint edge
pairs contribute products $\Delta_e\Delta_f$; each edge has
three disjoint partners, so their absolute sum is at most
$\tfrac32\sum_e\Delta_e^2\le3V/4$. The constant and linear
terms are $45h^2+9ht$.

For the other two estimates, apply \cref{lem:all-forests} to
the positive weighted families. Symmetry gives edge incidence
weights $3\cdot95/10=57/2$ and $4\cdot75/10=30$.
Use $c_3=2$ and $c_4=13/2$ to obtain the claimed errors.
\end{proof}

\begin{proposition}[Explicit five-coordinate excess penalty]
\label{prop:k5-penalty}
Suppose $\mathcal D$ is loopless and $T_{q+1}$-free, $q\ge8400$,
and all conditional bad degrees are at most $M$, where $h\le M\le50h$.
Then
\begin{equation}
 d\le b_5(h)-\gamma_5(q)t,
 \qquad
 \gamma_5(q)=1-\frac{7209}{q}
 -\frac{18239943}{2q^2}-\frac{1560000030}{q^3}>0.
 \label{eq:k5-penalty}
\end{equation}
\end{proposition}
\begin{proof}
Here $M\le1/168$, so both subtracted coefficients in
\eqref{eq:k5-closure} are nonnegative. Substitute
\eqref{eq:k5-I2}--\eqref{eq:k5-T4} to get
\begin{align*}
 d\le b_5(h)
 &+\left(-1+9h-\tfrac{57}{2}h^2+30h^3\right)t\\
 &+\left(\tfrac94+57M+195M^2\right)V.
\end{align*}
By \cref{lem:variance}, $V\le64Mt$. Using $M\le50h$ gives
the coefficient $-\gamma_5(q)$. All the coefficients subtracted
in $\gamma_5(q)$ are positive, so it increases with $q$, and
\[
 \gamma_5(8400)=\frac{195639979}{19756800000}>0.
\]
\end{proof}

For $q\ge8400$, \eqref{eq:appM} gives $M<50h$. Consequently
\Cref{prop:k5-penalty} contradicts $d>B_5(q)$.

\subsection{Six positions}\label{sec:k6}
Here $A=15$, $L=90$, and $c=88$. The following small-graph
counts give a substantial improvement on the general threshold.
They are derived below, so no exhaustive computation is needed
for the proof.

\begin{lemma}[Counts on six coordinate vertices]\label{lem:six-counts}
The numbers $n_{6,r}$ of bipartite graphs of rank $r$ are
\begin{equation}
 (n_{6,0},\ldots,n_{6,5})=(1,15,105,480,1545,3031).
 \label{eq:six-bip-counts}
\end{equation}
The bipartite cyclic graphs with an odd number of edges have
counts 405 at rank four and 490 at rank five. Positive-sign
non-bipartite graphs have counts
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Edges & Rank three & Rank four & Rank five\\
\midrule
4&240&0&0\\
6&15&1270&2520\\
8&0&270&6060\\
10&0&6&2997\\
12&0&0&455\\
14&0&0&15\\
\midrule
Total&255&1546&12047\\
\bottomrule
\end{tabular}
\end{center}
Among these, exactly 360 are triangle-free; all have rank five.
\end{lemma}
\begin{proof}
The connected bipartite graphs on four and five vertices have
counts $16+3=19$ and $125+60+10=195$. The counts on six vertices,
by number of edges, are
\[
 \begin{array}{c|rrrrr}
 |E|&5&6&7&8&9\\ \hline
 \text{connected bipartite}&1296&1140&480&105&10.
 \end{array}
\]
There are $6^4=1296$ trees. With six edges, a connected
bipartite graph is unicyclic. There are 60 six-cycles. For
each of the 45 four-cycles, the two remaining vertices extend
it as a tree in $4^2+2\cdot4=24$ ways, giving $60+45\cdot24=1140$.
With seven edges, the bipartition has sizes two and four or
three and three. Deleting one edge from $K_{2,4}$ gives
$15\cdot8=120$ graphs, and deleting two from $K_{3,3}$ gives
$10\cdot36=360$. These graphs remain connected. The eight-edge
count is $15+10\cdot9=105$, and the nine-edge count is ten.
The sum is 3031.

The rank-three bipartite counts, according to component sizes,
are $15\cdot19+60\cdot3+15=480$ for types $(4,1,1)$,
$(3,2,1)$, and $(2,2,2)$. At rank four they are
$6\cdot195+15\cdot19+10\cdot9=1545$ for types $(5,1)$,
$(4,2)$, and $(3,3)$. Ranks at most two give the first three
entries of \eqref{eq:six-bip-counts}.

The negative bipartite cyclic graphs of rank four are a
cycle-pendant graph with an isolated vertex ($6\cdot60$) or
a four-cycle and a disjoint edge (45), totalling 405. At rank
five they have seven or nine edges, totalling $480+10=490$.

For the non-bipartite table, four edges give a triangle and an
extra edge: $20\cdot12=240$. Six edges at rank three give
a $K_4$ and two isolated vertices, counted by 15. Six edges
at rank four give $6\cdot195=1170$ connected five-vertex
non-bipartite graphs, 90 graphs of type $(K_4-e)\cup K_2$, and
10 pairs of triangles, totalling 1270. Of the
$\binom{15}{6}=5005$ six-edge graphs, the disconnected ones
number $6\cdot205+90+15+10=1345$; subtract these and the 1140
connected bipartite graphs to obtain 2520.

With eight edges, the 270 disconnected graphs consist of an
eight-edge graph on five vertices and an isolate. Of the
remaining $\binom{15}{8}-270$ graphs, 105 are bipartite, leaving
6060. With ten edges, the only disconnected cases are the six
copies of $K_5$ plus an isolate, leaving
$\binom{15}{10}-6=2997$ connected cases. Twelve and fourteen
edges give $\binom{15}{12}=455$ and $\binom{15}{14}=15$.

Finally a triangle-free non-bipartite graph on six vertices
contains a chordless five-cycle. Its remaining vertex has at
most two neighbours on that cycle, since its neighbours must
be independent. An even edge count therefore forces exactly
one such neighbour. These are five-cycles with a pendant edge,
of which there are $6\cdot12\cdot5=360$.
\end{proof}

\begin{lemma}[Six-coordinate bounds]\label{lem:k6-estimates}
If all conditional bad degrees are at most $M\le1$, then
\begin{align}
 d\le\cL
 &-(1-255M-1546M^2-12047M^3)\tau\nonumber\\
 &-(1-1620M-3400M^2)\omega.
 \label{eq:k6-closure}
\end{align}
Moreover, for $h\le M$,
\begin{equation}
 \cL\le b_6(h)+\frac{b_6'(h)}{15}t
 +\left(7+192M+2678M^2+\frac{60620}{3}M^3\right)V.
 \label{eq:k6-functional}
\end{equation}
\end{lemma}
\begin{proof}
Repeat the proof of \cref{prop:closure}, now using
\Cref{lem:six-counts}. Positive non-bipartite graphs containing
a triangle contribute at most $M^{r-2}\tau$ each. The 360
triangle-free positive graphs contribute at most
$M^3\tau+4M^2\omega$ each, by \cref{lem:odd-reduction}.
The negative bipartite cyclic differences contribute at most
$4(405M+490M^2)\omega$. Together with $-\tau-\omega$ this
gives \eqref{eq:k6-closure}. Substitute the counts
\eqref{eq:six-bip-counts} and $c_2=1/2,c_3=2,c_4=13/2,c_5=20$
in \eqref{eq:Jk} to obtain \eqref{eq:k6-functional}.
\end{proof}

For $q\ge150000$, \eqref{eq:appM} gives $M<90h\le3/5000$.
At $M\le3/5000$ we have
\[
 255M+1546M^2+12047M^3<\frac15,\qquad
 1620M+3400M^2\le\frac{121653}{125000}<1.
\]
Thus the two subtracted terms in \eqref{eq:k6-closure} may be
dropped. By \cref{lem:variance}, $V\le88Mt$. Since
\[
 \frac{b_6'(h)}{15}=-1+14h-78h^2+196h^3-\frac{541}{3}h^4,
\]
the coefficient of $t$ in the resulting upper bound is at most
$-1+\Lambda(h)$, where
\[
 \Lambda(h)=55454h+136857600h^2
       +171799056196h^3+116666827200000h^4.
\]
All coefficients are positive, and direct rational substitution
gives $\Lambda(1/150000)<2/5$. Consequently
$d\le b_6(h)-(3/5)t\le b_6(h)$, a contradiction. This proves the
last assertion of \cref{thm:general}.

\section{Further counts for small parameters}\label{sec:counts}
We record a more general permutation count and distinguish two
interpretations of the shift construction.

\subsection{Uniform permutation laws}
Let $p,t$ be derangements of $[q]$ and use the $q$ rows $(a,p(a),pt(a))$
with equal weights. The bad matchings on $01,12,23$ are identities;
those on $02,13,03$ are $p,t,pt$ respectively. No triangle is
consistent: the tests on triangles $012,123$ would give a fixed point
of $p,t$, respectively, and those on $013,023$ would give one of
$p,t$, respectively. The three cycle counts in order $0123,0132,0213$
are $\mathrm{fix}(pt)$, $\mathrm{fix}(p^{-1}t)$ and
$\kappa(p,t)=|\{z:pt(z)=tp(z)\}|$. Thus the number of allowed words is
\[
 q^4-6q^3+15q^2-16q+
 \mathrm{fix}(pt)+\mathrm{fix}(p^{-1}t)+\kappa(p,t).
\]
Indeed every two-edge set admits $q^2$ assignments, each of the
sixteen spanning trees admits $q$, and all remaining cyclic edge
sets contain a triangle. For even $q$ all three correction terms
can equal $q$ precisely when $p=t$ is an involution. For odd $q$
their sum is at most $3q-3$: if neither fixed-point count is $q$,
both are at most $q-2$; otherwise $t=p$ or $p^{-1}$ and the other
count is $\mathrm{fix}(p^2)\le q-3$. The odd construction attains
this bound.

\subsection{Cyclic and ordinary shifts}
Consider $(a,b,c,d)\in[q]^4$ subject to
\[
 a\ne b,\quad b\ne c,\quad c\ne d,\quad
 a+1\ne c,\quad b+1\ne d,\quad a+2\ne d.
\]
With addition modulo $q\ge3$, the choice $p=t$ equal to the cyclic
shift gives $q^4-6q^3+15q^2-14q$. With ordinary integer addition,
the number for $q\ge2$ is instead
\begin{equation}\label{eq:linearcount}
 q^4-6q^3+19q^2-32q+22.
\end{equation}
For $q=1$ the number is zero. To prove \eqref{eq:linearcount}, let
$x_0,x_1,x_2,x_3$ denote $a,b,c,d$. On a bad edge $i<j$ we have
$x_j-x_i=j-i-1$. Set $y_i=x_i-i$, so that a bad edge requires
$y_j=y_i-1$. No triangle is consistent. In a consistent connected
component choose a root and propagate the differences of the $x_i$
along a spanning tree. If the difference between the maximum and
minimum propagated values is $s$, there are $q-s$ translations into
$[q]$. For clarity the following table gives the multiset of spans
of the nontrivial components, recorded with multiplicities; isolated
vertices supply a factor $q$ each.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Edges & Spans (multiplicity) & Sum of intersection sizes\\
\midrule
1 & $0\ (3),\ 1\ (2),\ 2\ (1)$ & $6q^3-4q^2$\\
2, adjacent & $0\ (2),\ 1\ (6),\ 2\ (4)$ & $12q^2-14q$\\
2, disjoint & $(0,0),\ (1,1),\ (2,0)$ & $3q^2-4q+1$\\
3, tree & $0\ (1),\ 1\ (6),\ 2\ (9)$ & $16q-24$\\
4, cycle & $1\ (1),\ 2\ (1)$ & $2q-3$\\
\bottomrule
\end{tabular}
\end{center}
For adjacent pairs the three spans on each of $012,123$ are $0,1,1$,
and on each of $013,023$ they are $1,2,2$.
For trees the four stars have spans $2,1,1,2$. The twelve paths,
taken in lexicographic order of their vertex sequences with the smaller
endpoint first, can be checked by adding the signed differences
$j-i-1$ along forward steps and their negatives along reverse steps. Their spans are listed below:
\[
 \begin{array}{c|rrrrrrrrrrrr}
 \text{path}&0123&0132&0213&0231&0312&0321&1023&1032&1203&1302&2013&2103\\ \hline
 \text{span}&0&1&2&1&2&2&1&2&2&2&1&2
 \end{array}
\]
The consistent four-cycles are $0132$ and $0213$; the remaining
cycle forces $a=d=a+2$. Every larger edge set contains a triangle.
Alternating the column sums starting with $q^4$ proves the formula.
In particular the ordinary shift count does not in itself give a
palette construction by permutations of $[q]$.

\subsection{A finite permutation check for five positions}
For comparison, take $k=5$, $q=4$, and restrict \eqref{eq:labels}
to four equally weighted colours with each label map a permutation.
After naming each colour by its first label we may take
$\lambda_0=\mathrm{id}$. There are $(4!)^3=13824$ triples of remaining
permutations. In this restricted class the largest count is
$124=P_5(4)$; the three maximisers have
$(\lambda_1,\lambda_2,\lambda_3)=(p,\mathrm{id},p)$ with $p$ a
fixed-point-free involution. The following Python code verifies the finite count. It counts each word once, testing all new pairs
as soon as its next entry is chosen.
\par\noindent\begin{minipage}{\linewidth}
\small
\begin{verbatim}
from itertools import permutations, product
Q = (0, 1, 2, 3)
S = list(permutations(Q))

def count(L, word=()):
    j = len(word)
    if j == 5:
        return 1
    return sum(count(L, word + (c,)) for c in Q
               if all(L[j-1][word[i]] != L[i][c] for i in range(j)))

counts = {P: count((Q,) + P) for P in product(S, repeat=3)}
assert max(counts.values()) == 124
assert {P for P in counts if counts[P] == 124} == {
    (p, Q, p) for p in S if all(p[i] != i and p[p[i]] == i for i in Q)}
\end{verbatim}
\end{minipage}\par
This check is independent of the proofs and gives no upper bound
for general palettes at $q=4$.
\bigskip

\noindent\textbf{AI Disclosure.} This manuscript was prepared with assistance from ChatGPT 6.3 Astra. The results have been formally verified in Lean 4. The authors are carrying out manual verification of the arguments, and a revised, fully manually checked version will be resubmitted later. The Lean certificate is available at https://github.com/lhk79472-collab/uniform-turan-lean4.

\pdfbookmark[1]{References}{bibliography}

\end{document}